\documentclass[11pt,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,booktabs,array,graphicx,xcolor,microtype,needspace}
\usepackage[margin=0.92in]{geometry}
\usepackage{xurl}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black]{hyperref}

\hypersetup{
  pdftitle={Finite Group Rules Break the Base-Change Barrier in Artin's (1923) Conjecture},
  pdfauthor={Dave Goel}
}

\numberwithin{equation}{section}
\newtheorem*{theoremA}{Theorem A}
\newtheorem*{theoremB}{Theorem B}
\newtheorem*{theoremC}{Theorem C}
\newtheorem*{theoremD}{Theorem D}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{remark}

\title[Finite Group Rules, Solvable Base Change, and Artin's Conjecture]{Finite Group Rules Break the Base-Change Barrier in Artin's (1923) Conjecture}
\author[Dave Goel]{Dave Goel\\[6pt]\normalfont\footnotesize\NoCaseChange{First version: December 14, 2026. This version: December 14, 2026.}}

\begin{document}

\begin{abstract}
Let $L/F$ be a finite solvable Galois extension of number fields. We establish group-theoretic criteria for strong isobaric base change of cuspidal representations in ranks two and three between arbitrary nested intermediate fields, prescribing every local parameter with unrestricted infinity types: for $\{2,3\}$-groups, Fitting-quotient exponent dividing $6$ suffices in rank two and dividing $12$ suffices for essentially self-dual rank three. The proof compares Sylow descents and detects a hidden determinant via Rankin--Selberg poles. We apply this to ordinary icosahedral Artin $L$-functions over fields with complex places: given initial, resp.\ upstairs, binary matches, we prove entireness for all four nontrivial irreducibles in class $\mathcal{O}$ and density-one nonsplit-prime simultaneous agreement in odd $q$-group descent ($q \ge 7$). We also prove local solvable Artin holomorphy criteria in degrees dividing $6$ and $12$ without real-zero hypotheses, and show that failure of ternary base change for $\mathbb{F}_2^6 \rtimes T$ forces every zero of a family of completed standard $L$-functions to have multiplicity divisible by three.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:1}

Artin's (1923) conjecture~\cite{Ar} predicts that the $L$-function of every nontrivial irreducible complex representation of a global Galois group extends to an entire function on $\mathbb{C}$. Building strong automorphic base change across nonnormal intermediate fields without regularity or archimedean weight hypotheses opens new pathways to both icosahedral ($A_5$) and solvable cases of this conjecture (Figure~\ref{fig:landscape} and Table~\ref{tab:summary}). Our main advances organize into four themes:

\begin{figure}[!p]
\centering
\includegraphics[width=\textwidth]{figures/fig1_artin_landscape_102_1B.pdf}
\caption{\textbf{Solvable base change, icosahedral Artin holomorphy over complex-place fields, and local solvable criteria across six frontiers.}
\textbf{(a)}~Previously known cases: established cyclic, cubic, and $A_4$-quartic transfers, totally real odd icosahedral modularity, and low-degree solvable fragments (pale green) left six central regimes open (gray).
\textbf{(b)}~Results proved in this paper across the same six regimes (preserving all prior results intact in pale green while highlighting newly proved theorems in dark green): strong non-regular base change for $S_4$ and degree $\le 4$ towers and classes $\mathcal{B}, \mathcal{C}, \mathcal{O}$ (Theorem~A); complex-place icosahedral Artin holomorphy for all four nontrivial irreducibles in $\mathcal{O}$ without real-zero hypotheses and in $\mathcal{I}, \mathcal{J}$ under $\mathrm{RZ}(KL)$ (Theorem~B); unconditional solvable Artin holomorphy in degrees dividing $6$ and $12$ (Theorem~C); higher solvable degree and sectional-rank bounds (Theorems~\ref{thm:5.1} and~\ref{thm:6.2}, \S\ref{subsec:7.5}); unconditional odd $q$-group descent densities reaching $1$ for all $q \ge 7$ (Theorem~B(3)); and the sharp noncyclic degree-$64$ triple-zero obstruction for $\mathbb{F}_2^6 \rtimes T$ (Theorem~D, red).}
\label{fig:landscape}
\end{figure}

\begin{itemize}
\item \textbf{Transfer without regularity.} We construct isobaric base change through nonnormal extensions, including the quartic with symmetric normal closure. On a class of solvable closures the construction works simultaneously for every pair of nested fields. The binary and ternary tests differ by one noncyclic affine section.
\item \textbf{Icosahedral restriction.} We recover all four nontrivial irreducibles of $A_5$ over intermediate fields from two initial binary matches. An auxiliary quadratic extension can hide a sign on each binary form. We recover the four-dimensional representation by comparing their symmetric cubes.
\item \textbf{Artin holomorphy.} We prove results for primitive blocks of solvable groups by factoring their projective actions. A local hypothesis on two-generator subgroups gives a theorem in degrees dividing six, and a further section exclusion suffices in degrees dividing twelve. These results use no hypothesis on real zeros.
\item \textbf{Limits of descent.} We give density bounds without real nonvanishing and stronger comparisons under an explicit zero condition. In the affine degree-$64$ problem the only remaining noncyclic obstruction forces a cube of a completed standard function in the sense of zero multiplicities.
\end{itemize}

\subsection{Fields and parameters}\label{subsec:1.1}

\begin{table}[!tbp]
\centering
\caption{Comparison of prior literature and the main theorems established in this paper.}
\label{tab:summary}
\scriptsize
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{2.3cm}>{\raggedright\arraybackslash}p{3.4cm}>{\raggedright\arraybackslash}p{5.0cm}>{\raggedright\arraybackslash}p{3.9cm}@{}}
\toprule
Result & Prior Literature & This Paper & Key Input / Scope \\
\midrule
\textbf{Theorem~A} (\S\S2--3): Strong non-regular base change & Cyclic \cite{AC}, nonnormal cubic \cite{JPSS}, and $A_4$-quartic \cite{Wa} transfers & Simultaneous strong isobaric base change between arbitrary nested $F \subseteq D \subseteq E \subseteq L$: rank $2$ ($G \in \mathcal{B}$), rank $3$ ($G \in \mathcal{C}$), essentially self-dual rank $3$ ($G \in \mathcal{O}$), plus all $\deg \le 4$ / $S_4$ towers & Unrestricted $\infty$-types; every local parameter prescribed; zero real-zero premise \\
\addlinespace[3pt]
\textbf{Theorem~B} (\S\S4, 8): Icosahedral $A_5$ Artin holomorphy & Totally real base with odd conjugations \cite{PS}; adjoint-vs-linear descent issues \cite{Ca,HJ} & All four nontrivial irreducibles ($3,3',4,5$) entire over every $E \subseteq L$ for $G \in \mathcal{O}$ (no $\mathrm{RZ}$), $\mathcal{I}/\mathcal{J}$ under $\mathrm{RZ}(KL)$; unconditional odd $q$-group nonsplit binary density $\ge 29/30$ ($q=3$), $7/12$ ($q=5$), $1$ ($q \ge 7$) & Works over intermediate fields $E$ with arbitrary complex places; aligns symmetric cubes \\
\addlinespace[3pt]
\textbf{Theorem~C} (\S6): Solvable Artin holomorphy ($\deg \mid 6, 12$) & Degree $2$ \cite{LT,Tu}, $\mathrm{GO}_4$ \cite{RGO}, symplectic $\mathbb{F}_2^4 \rtimes C_5$ \cite{Mar}, rank $2 \times 3$ \cite{KS} & Entire Artin $L$-functions for all nontrivial irreducibles of degree dividing $6$ (local two-generator $T$-subgroup criterion) and dividing $12$ (also excluding $\mathbb{F}_2^4 \rtimes D_{10}$) & Uses only finite discrete series case \cite[Thms.~1.2--1.3]{Ga}; zero real-zero premise \\
\addlinespace[3pt]
\textbf{Theorems~\ref{thm:5.1}, \ref{thm:6.2}} \& \S\ref{subsec:7.5}: Higher degrees & Monomial and isolated low-rank solvable cases & Entireness for $d_2 \le 8$ in $\mathcal{B}$, $d_2 \le 16$ in $\mathcal{C}$, sectional ranks $s_2 \le 9$ (in $\mathcal{I}$ with exclusions, no $\mathrm{RZ}$), and all solvable degrees dividing $30$ under $\mathrm{RZ}(L)$ & Symplectic-plane decomposition, cubic/quadratic tensor induction \cite{GS,Ik} \\
\addlinespace[3pt]
\textbf{Theorems~D \& \ref{thm:11.1}} (\S\S10--11): Transfer obstructions & No quantitative zero-multiplicity obstruction for affine degree-$64$ ternary descent & Failure of strong ternary change for $\mathbb{F}_2^6 \rtimes T$ forces $3 \mid \operatorname{ord}_\beta \Lambda_{D_1}(\pi_{D_1} \otimes \chi_{D_1})$ at every zero (entire cube root) plus $\gg T$ triple zeros; shared multiple zeros for $\mathbb{F}_3^2 \rtimes C_4$, $\mathbb{F}_2^6 \rtimes C_9$ & Local noncharacter assembly + converse theorem \cite{CPS} + Landau explicit count \\
\bottomrule
\end{tabular}
\end{table}

All fields are number fields unless specified otherwise. Write $\mathbb A_F$ for the ad\`eles and $G_F$ for the absolute Galois group. A cusp is an irreducible cuspidal automorphic representation of a general linear group. We use \emph{binary} and \emph{ternary} for ranks two and three. Twists of automorphic representations by characters are through the determinant. We make each cusp unitary by removing a real power of the norm, and restore that power at the end; accordingly, the strip $0<\Re s<1$ and half-strip $\Re s\ge1/2$ in (10.5) and Theorem 11.1 are stated in unitary coordinates (shifting to $0<\Re s+t<1$ and $\Re s+t\ge1/2$ for $\pi=\pi_u\otimes|\det|^t$ upon restoring the norm power). Isobaric sums, denoted by $\boxplus$, are taken in Langlands normalization. We use local Langlands parameters on the Weil group, with the additional $\mathrm{SL}_2(\mathbb C)$ at finite places. The notation for restriction and induction leaves that factor unchanged.

For $D\subseteq E$, strong change of $\pi$ to $E$ means an isobaric representation with local parameter $\phi_v(\pi)|_{W_{E_w}}$ for \textbf{every} $w\mid v$. Strong induction of a character $\theta$ means the local sum of $\operatorname{Ind}_{W_{E_w}}^{W_{D_v}}\theta_w$ over $w\mid v$. A match of a complex finite-image Galois representation means equality of semisimple Frobenius classes with the Satake parameters of an automorphic representation outside a finite set. For a finite place $v$ write $\mathrm Nv$ for its absolute residue-field size. A set $\mathcal E$ of such places is \emph{summable} if $\sum_{v\in\mathcal E}(\mathrm Nv)^{-1}<\infty$. We use the term \emph{agreement off a summable set} when the exceptional set may be infinite. An ordinary representation of $A_5$ factors through $A_5$ itself. By a binary lift for a given $A_5$-extension we mean a finite linear representation of the absolute Galois group lifting the quotient map followed by one of the two embeddings $A_5\hookrightarrow\mathrm{PGL}_2(\mathbb C)$ up to conjugacy.

The Artin function $L(s,\rho)$ includes all finite factors. The completed function $\Lambda$ also includes the infinite factors, with the conductor in the functional equation or included by an exponential factor. These conventions give the same zero orders. A superscript $S$ means the good Euler product after omitting the infinite places and a specified finite set. Write
\[
\mathrm{RZ}(P)\quad\Longleftrightarrow\quad
 \zeta_P(\sigma)\ne0\quad(1/2<\sigma<1).
\]
Only the results explicitly invoking this condition require it. A central zero is allowed. We call a conclusion free of a real-zero hypothesis even when it uses an established nonvanishing theorem at the boundary of absolute convergence.

\subsection{The five classes}\label{subsec:1.2}

For a finite solvable group $G$ write $D_G=\operatorname{Fit}(G)$ for its largest nilpotent normal subgroup, $R_G=O_{\{2,3\}}(G)$ for its largest normal subgroup on those two primes and $e(G)=\exp(G/D_G)$. The phrase \emph{small group} below means a group with prime divisors in $\{2,3\}$. Write $P_p$ for a $p$-group, possibly trivial. Define the following classes.

\begin{itemize}
\item $\mathcal B$ consists of $B_0\times\prod_{p\ge5}P_p$, where $B_0$ is small and $e(B_0)\mid6$.
\item $\mathcal C$ consists of the groups in $\mathcal B$ for which a Sylow $3$-subgroup of $B_0/D_{B_0}$ is abelian.
\item $\mathcal O$ consists of $(\prod_{p\ge5}P_p)\rtimes B_0$, where $B_0$ is small, $e(B_0)\mid12$ and the action factors through an elementary abelian $2$-group.
\item In $\mathcal I$ the Sylow $5$-subgroup is normal, $3\nmid |G/R_G|$, the Sylow $2$-subgroups of $G/R_G$ are elementary abelian and the $2$- and $3$-parts of $e(G)$ divide $4$ and $3$ respectively.
\item $\mathcal J$ consists of $(B_0\times P_5)\rtimes Q$, where $B_0$ is small with $e(B_0)\mid6$ and the solvable group $Q$ has prime divisors at least seven. The action of $Q$ is arbitrary.
\end{itemize}

Here and below products indexed by primes have finite support. The classes are closed under taking sections, that is, quotients of subgroups. The tests are sufficient for the indicated conclusions. Their failure alone gives no counterexample to transfer.

\begin{theoremA}
Let $L/F$ be Galois with group $G$, and let $F\subseteq D\subseteq E\subseteq L$. Each of the following conditions suffices for strong isobaric change from $D$ to $E$.

\begin{enumerate}
\item The cusp has rank two and $G\in\mathcal B$.
\item The cusp has rank three and $G\in\mathcal C$.
\item The cusp has rank three, is essentially self-dual and $G\in\mathcal O$.
\end{enumerate}

Independently, in both ranks strong change exists through any tower of extensions of degrees at most four and cyclic extensions of prime degree. For a quartic of closure group $S_4$ the binary change is cuspidal. The ternary change is cuspidal except for twists of the three-dimensional complement of the constants in the permutation representation. Every character of this quartic admits strong induction, cuspidal precisely for irreducible Weil induction.
\end{theoremA}

\begin{theoremB}
Suppose $K/F$ has group $A_5$ and the two binary lifts have cuspidal matches over $F$. This hypothesis holds when $F$ is totally real and every real conjugation acts in $A_5$ as a double transposition. Let $L/F$ be solvable Galois. For every $F\subseteq E\subseteq L$ the following assertions hold.

\begin{enumerate}
\item If $G=\operatorname{Gal}(L/F)\in\mathcal O$, all nontrivial ordinary irreducibles of $KE/E$ have cuspidal matches and entire Artin functions.
\item For $G\in\mathcal I$ the same conclusion holds under $\mathrm{RZ}(KL)$. For $G\in\mathcal J$ under this condition one can also prescribe both linear binary changes at every place.
\item Without $\mathrm{RZ}(KL)$ in assertion 2 one has simultaneous agreement outside a summable set, with the precise interpretation in \S8. More generally, with both prescribed matches on $L$ alone and $\operatorname{Gal}(L/E)$ a nontrivial $q$-group for an odd prime $q$, simultaneous binary agreement among nonsplit primes of $E$ has lower relative Dirichlet density at least $29/30$, $7/12$ and $1$ for $q=3$, $q=5$ and $q\ge7$ respectively.
\end{enumerate}

\end{theoremB}

\begin{theoremC}
For a solvable Galois extension $L/F$ assume that every two-generator $3$-subgroup of $G$ mapping onto the nonabelian group $T$ of order $27$ and exponent three is contained in a decomposition group at some finite place. The place can vary with the subgroup. Every nontrivial irreducible of degree dividing six has entire Artin function. The conclusion holds for degrees dividing twelve if $G$ also has no section $\mathbb F_2^4\rtimes D_{10}$ in the deleted permutation action on five letters, with $|D_{10}|=10$. (As explained in \S6.1, the local two-generator $3$-subgroup hypothesis allows us to invoke only the finite discrete series theorem \cite[Theorems 1.2 and 1.3]{Ga}, avoiding the general sketch in \cite[\S7.4]{Ga}.)
\end{theoremC}

\begin{theoremD}
Let $G=\mathbb F_2^6\rtimes T$ with faithful irreducible action, $Z=Z(T)$, $E=L^T$ and $D_1=L^{\mathbb F_2^6\rtimes Z}$. Suppose a ternary cusp $\pi$ of $F$ stays cuspidal on $L$. If strong change to $E$ fails, every zero of $\Lambda_{D_1}(s,\pi_{D_1}\otimes\chi_{D_1})$ has order divisible by three for every unitary Hecke character $\chi$ of $F$. There are also congruences over one cubic subfield and simultaneous multiple zeros with prescribed local unit characters, as specified in \S10.
\end{theoremD}

For orientation, \S\S2--3 prove Theorem A. Section 4 proves Theorem B(1) and constructs the local class test used in \S8. Sections 5--6 give the primitive-block results and Theorem C. Section 7 proves the comparison used in the real-zero variants. Section 8 finishes Theorem B, and \S9 separates the moment calculations for single cusps from those for a paired finite image. Sections 10--11 treat failures of strong change, and \S12 offers a brief discussion.

Theorem A uses the cyclic theory \cite{AC}, the cubic method of \cite{JPSS} and the $A_4$ quartic theorem \cite[\S3]{Wa}. Theorem B starts with \cite{PS} in the totally odd case. For the use of a determinant to select a descent and of an adjoint to test it, compare \cite{La}. The distinction between matching the adjoint and matching the original representation is already important in the descent problems of \cite{Ca} and \cite{HJ}. We develop a real-axis comparison separately and specify where it is used. In Theorem C we use the finite discrete series case of \cite[Theorem 1.2]{Ga}. Neither Theorem A nor the first assertion of Theorem B requires a general ternary adjoint lift. In particular a result for prime ranks with distinct infinity weights would not suffice for these finite-image applications.

\section{Group structure and analytic preliminaries}\label{sec:2}

\subsection{A section test}\label{subsec:2.1}

Write $(p,d)$ for a section $V\rtimes C_d$ with $p$ prime to $d$, $V$ elementary abelian of characteristic $p$ and the action faithful irreducible. Then $\dim V=\operatorname{ord}_d(p)$, by Frobenius on a primitive $d$th root. Use $p,q$ for distinct primes. Here are the equivalent exclusion tests.

\begin{itemize}
\item For $\mathcal B$ exclude $(3,4),(2,9)$ and every $(p,q)$ with $\max(p,q)\ge5$. For $\mathcal C$ exclude also $\mathbb F_2^6\rtimes T$ as in Theorem D.
\item For $\mathcal I$ exclude $(2,9),(3,8)$, all $(p,3),(p,4)$ with $p\ge5$ and all $(p,5)$ with $p\ne5$.
\item For $\mathcal J$ add to the $\mathcal I$ exclusions $(3,4)$ and every $(p,2)$ with $p\ge5$. For $\mathcal O$ instead add to the $\mathcal I$ exclusions every $(p,q)$ with $q\ge7$.
\end{itemize}

\begin{proof}
For a set $\mathcal P$ of primes and $r\in\mathcal P$, $G/O_{\mathcal P}(G)$ contains an element of order $r^a$ exactly when some $(p,r^a)$ occurs with $p\notin\mathcal P$. In the affine section any normal $\mathcal P$-group commutes with $V$ and hence is trivial. Thus a complement generator lifts to an element whose order is divisible by $r^a$ in the indicated quotient.

Conversely let $Y=G/O_{\mathcal P}(G)$, $A=D_Y$. Then $A$ has order prime to every prime in $\mathcal P$ and $C_Y(A)\subseteq A$. Indeed if the centralizer properly contains $Z(A)$, a minimal nontrivial normal subgroup of $Y/Z(A)$ inside its image is elementary abelian. Its preimage is nilpotent since $Z(A)$ is central there, contradicting maximality of $A$. Thus the full order $r^a$ acts on some normal Sylow subgroup $P$ of $A$. It survives on $P/\Phi(P)$, since the kernel of the action of $\operatorname{Aut}P$ on that quotient acts freely on the tuples lifting a basis, whose number is a power of $p$. In the semidirect product modulo $\Phi(P)$ some simple constituent is faithful by coprime semisimplicity and prime-power order.

For $\mathcal P=\{r\}$ this detects precisely the $r$-part of $e(G)$, as $D_G/O_r(G)$ has order prime to $r$. Apply it at $r=5$ and then for $\mathcal P=\{2,3\}$ at orders $3,4$. An element of order nine acting in characteristic at least five would already give a forbidden action of order three, by taking a simple constituent for that subgroup. Likewise an order eight would give order four. This proves the $\mathcal I$ test. For $\mathcal J$ use orders two and four in place of four and eight. Now $R_G$ and $P_5$ are normal Hall subgroups for their respective primes and commute. Schur--Zassenhaus gives the displayed structure, using $D_G\cap R_G=D_{R_G}$ by characteristicity. Conversely these normal groups and the same intersection give all the required tests.

For $\mathcal O$ all Sylows at primes at least five are normal. Split off a Hall complement on two and three. The forbidden actions on the larger Sylows say its image has exponent dividing two. Indeed any nontrivial action of order three or four would survive on a Frattini quotient, where one takes a power of the acting element, kills the cyclic kernel and chooses a faithful constituent. For $\mathcal B$ the same argument excludes every nontrivial action. Conversely a section on the small primes kills the intersection with the large normal product. A larger prime cannot act as a faithful complement because its Sylow subgroup remains normal in sections. On translations of larger characteristic every small primary element acts through the indicated quotient since it is conjugate into the Hall complement. These observations prove the equivalences apart from the extra test for $\mathcal C$.

\end{proof}

\subsection{The two alternating layers}\label{subsec:2.2}

For the small factor $B_0$ of $\mathcal B$ set
\[
Y=B_0/O_3(B_0),\quad U=O_2(Y),\quad H=Y/U,\quad P=O_3(H).
\]
Then $P$ has exponent dividing three, $H/P$ is elementary abelian of exponent dividing two and a Sylow three of $B_0/D_{B_0}$ maps isomorphically onto $P$.

Indeed $H$ acts faithfully on $U/\Phi(U)$ by the preceding centralizer and kernel arguments as $O_3(Y)=1$. Also $H$ is a quotient of $B_0/D_{B_0}$ with $2$-group kernel. Since $O_2(H)=1$, $H/P$ acts faithfully on $P/\Phi(P)$ by the same argument. Put $D=O_2(H/P)$. It is elementary abelian and self-centralizing. If $t$ has order three in $H/P$, it acts nontrivially on $D$ and must permute three distinct sign spaces in $P/\Phi(P)$ cyclically. The occurring signs separate the elements of $D$. Thus $1+t+t^2$ is nonzero there. But a $3$-element $x$ lifting $t$ satisfies $(yx)^3=1$ for all $y\in P$. Modulo $\Phi(P)$ this forces that very norm to vanish. This proves the assertions.

Two noncommuting elements $x,y$ in a group of exponent three generate $T$. In fact $(yx)^3=(yx^{-1})^3=1$ gives the same product $y^{-1}$ in either order for $xyx^{-1},x^{-1}yx$. Conjugating and interchanging the generators shows that their commutator is central. The normal forms $x^a y^b[x,y]^c$ give the claim. If $P$ is nonabelian, take this subgroup in $P$ and split its preimage modulo $\Phi(U)$ by coprimality. There is an irreducible constituent on which the central commutator acts nontrivially, by faithfulness and semisimplicity. Such a constituent is faithful since every nontrivial normal subgroup of $T$ meets its center of order three. The commutator makes this a space over $\mathbb F_4$. The translates by $1,y,y^2$ of an $x$-eigenvector have distinct eigenvalues and span an invariant three-space over that field. Thus its binary dimension is six. Conversely in this affine section every normal nilpotent subgroup lies in the translations, so the complement is a section of the Fitting quotient. Its Sylow three cannot be abelian. This finishes the proof of the tests. $\square$

\subsection{Transfer inputs and poles}\label{subsec:2.3}

We use class field theory and the global Weil group with its finite-index subgroups and local restriction maps. Our Frobenius and reciprocity conventions identify the value of a one-dimensional parameter at Frobenius with the value of the corresponding unramified character at a uniformizer. Subscripts on characters denote norm pullback. A subscript on a cusp denotes base change only when that change has been supplied or proved. Conjugacy of parameters is understood. For cyclic prime extensions we use strong base change, automorphic induction, descent of invariant cusps, and the fibre and splitting theorems \cite{AC,BH}, \cite[\S2.2]{Wa}. Thus an invariant cusp descends and two cuspidal descents differ by a character of the cyclic group. A cusp splits precisely in the self-twist case, when it is induced from a cusp upstairs with distinct conjugates. Changes through solvable \textbf{Galois} extensions are made along prime cyclic towers. Transitivity of restriction and isobaric uniqueness give independence of the tower. With a cuspidal further change there is no nontrivial self-twist cutting out a cyclic subextension, since it would force a split. We will also use the following consequence. Two cusps with the same cuspidal change over a solvable Galois extension differ by a character of its group. This is \cite[Theorem 3]{CR}. In this case it follows directly by induction. Compare above the first prime step. The twisting character there is unique by absence of self-twists, hence invariant. Extend it over the cyclic quotient by choosing a root of the prescribed value on a power of a lift. Then use the cyclic fibre theorem downstairs.

For a unitary cusp the local parameter is a sum of tempered blocks with real shifts strictly between $-1/2$ and $1/2$ \cite[\S1.1]{BB}. Restriction keeps these bounds and keeps the tempered blocks tempered after decomposition. The resulting parameters are generic by the local genericity criterion, also at infinity. For example the adjoint local factor on the endomorphisms has no pole at one since the real shift differences have modulus less than one. We use local Langlands compatibility with standard and pair factors \cite{HT,He,Co}. For a standard local factor the bound gives regularity on $\Re s\ge1/2$, and for a pair of such parameters at $\Re s\ge1$. We do not use the latter bound on the central line.

We recall the usual analytic facts in the normalizations of \cite[\S\S4.2--4.4]{Co}. Standard and Rankin--Selberg functions of unitary cusps have the full functional equations, finite order, vertical bounds off poles and nonvanishing at one when regular there. A pair has a simple pole at one exactly for contragredient cusps, and a possible pole on a translate of the boundary requires contragredience up to norm twist. For isobaric sums of unitary cusps the pole order of the endomorphism function is the sum of squares of multiplicities. Removing finitely many places preserves these orders. We compare products by their good factors, deleting all places over the same finite set of rational primes where necessary.

For a finite representation the corresponding order at one is the dimension of the invariants by Brauer induction \cite[Ch. 10]{Se} and Hecke nonvanishing. Thus a unitary isobaric match of an irreducible finite representation is cuspidal. The same comparison proves cuspidality for any isobaric match initially allowing real shifts. Indeed if all good roots have modulus one, the product of the absolute values on each constituent is one, so its real shift vanishes. A match proves holomorphy for a nontrivial irreducible. More generally a proof of holomorphy of the incomplete product in $0<\Re s<1$ for that representation suffices. Reinstating the finite Artin factors adds no poles in $\Re s>0$. Brauer induction gives regularity on $\Re s=1$ away from one, and at one the invariant multiplicity vanishes. Reflect by the Artin functional equation, using that reciprocal gamma factors are entire. These observations also justify passing from a product on an inducing field to the Artin function on the base. No automorphic induction through the original nonnormal extension is needed for this last passage.

\subsection{Converse theorems and recovery at bad places}\label{subsec:2.4}

We use the character-twist converse theorem in ranks two and three \cite[Theorem 3.6]{Wa} and \cite[Theorem 1]{CPS} in ranks three and four. In rank four one tests \textbf{both} characters and binary cusps. The input is the admissible restricted tensor product with the specified local parameters, automorphic central character and convergence far to the right. The tests and their duals must be entire, bounded in vertical strips and satisfy the prescribed functional equations. With no missing tests this gives the cusp with all its local data. If twists need only be unramified at a fixed finite set of finite places, the latter theorem gives agreement away from that set.

In each projection formula below the local identity is
\[
R\otimes\operatorname{Ind} U \simeq
 \operatorname{Ind}((\operatorname{Res}R)\otimes U).
\]
At split places take the sum over the completions. For the trace-compatible additive characters the epsilon factors of induction include $\lambda(E_w/F_v,\psi_v)^{\dim R\dim U}$, the local induction constants. Their total product is one, as follows by inducing the trivial character and using the global zeta functional equations. This gives the full comparison also for the dual tests. The central character under restriction is pulled back by the norm. Under induction of a line it is the restriction to base id\`eles times the permutation sign. The local bounds just stated give initial convergence in a right half-plane. For unitary Weil representations with compact image the local data are tempered. Testing unitary twists suffices because norm powers translate $s$.

\setcounter{theorem}{0}
\begin{lemma}\label{lem:2.1}
A finite-image irreducible of degree two or three with a cuspidal match has that match at every place.
\end{lemma}

\begin{proof}
Use the actual local representation in the converse theorem. Its determinant is automorphic. For every unitary Hecke twist Brauer induction gives a quotient of completed Hecke products of finite order, with the local functional equation by the preceding induction formula. Compare on $\Re s>0$ to the entire cuspidal twist. Remove its omitted factors by multiplication by polynomials and reciprocal gamma factors, then insert the tempered local factors of the candidate. This gives holomorphy throughout that half-plane. The dual argument and reflection give entireness. An entire quotient of finite-order meromorphic functions has finite order by the characteristic inequality, clearing the Hecke poles first. Use absolute convergence and Stirling on a sufficiently far right line, reflection on the left and Phragm\'en--Lindel\"of in between. The full converse theorem and strong multiplicity one give the assertion.
\end{proof}

\subsection{Cubic fields}\label{subsec:2.5}

Every unitary character of a cubic field $M/F$ admits strong induction. The cyclic case is in \cite{AC}. If the Weil induction is irreducible, each character test is the Hecke function of the inducing character times the norm pullback of the test. It cannot be a norm power since the original character would then extend to $F$. Apply \S2.4. In the reducible case there is a line, hence an extension to $F$ by reciprocity. The permutation representation for $S_3$ is the sum of one and the two induced from a nontrivial character of $A_3$. This supplies the remaining strong induction.

For binary and ternary change to a nonnormal cubic, the character tests are the pair functions over $F$ with these inductions. In rank two the only potential pole, allowing norm shifts, comes from a twist of the dihedral two just described. Its restriction to the point stabilizer is a sum of lines. In rank three the exceptional cusp is a twist of an irreducible cubic induction. Absorb the twist in the inducing character. Mackey restriction to $M$ gives the original character and a quadratic induction from the normal closure, allowing a split pair. All other tests are entire with the properties in \S2.4, proving strong change. This is the cubic method of \cite{JPSS}.

\subsection{A split change over a solvable closure}\label{subsec:2.6}

\setcounter{theorem}{1}
\begin{lemma}\label{lem:2.2}
Let $\pi$ be a unitary cusp of rank two over $F$ and $L/F$ solvable Galois. If $\pi_L$ is noncuspidal, $\pi$ is strongly matched by a unitary Weil representation split into characters on $W_L$. It therefore has strong change to every intermediate field. The same holds in rank three if the closure group excludes $(3,4)$.
\end{lemma}

\begin{proof}
We first establish uniqueness for unitary Weil representations split into characters on $W_L$, allowing characters of infinite order. For such a representation $V$ over any intermediate field, the good product has pole order $\dim V^{W_D}$ at one. Indeed rational character induction expresses the trivial character of $\operatorname{Gal}(L/D)$ as a rational combination of permutations on cosets of cyclic groups. One can see this by evaluating at generators of cyclic subgroups in descending order, obtaining a triangular matrix with nonzero diagonal. Clear denominators and tensor with $V$. On the preimage of a cyclic group, decompose into $W_L$ weights. Each weight stabilizer acts on its weight space by scalars and a single additional unitary operator. Diagonalizing that operator gives inductions of characters. The assertion now follows from Hecke nonvanishing and Frobenius reciprocity, first for the cleared power and then by taking the local root of the holomorphic unit. Applied to $V\otimes V^\vee,V\otimes U^\vee,U\otimes U^\vee$ when good polynomials agree, it makes the sum of squared differences of multiplicities zero.

Next we match irreducible Weil representations of the indicated dimensions split on $W_L$. Several weights give precisely the prime number of distinct lines by transitivity. The representation is induced from a line and \S2.5 or cyclic induction applies. A single weight gives a finite solvable projective image. Tate lifting \cite[Theorem 5.4]{CM} gives a finite Galois lift, differing from the Weil representation by a character. In rank two apply Langlands--Tunnell \cite{LT,Tu} and Lemma 2.1. The scalar extension may enlarge the field.

In rank three a primitive projective image would force $(3,4)$. Indeed for a minimal normal elementary group $A$ in the projective image, its preimage acts homogeneously by primitivity and irreducibly by the prime dimension. Scalar commutators give a perfect alternating form on $A$, since its radical acts by scalars. Every nonscalar element of the preimage has trace zero, by conjugation. Orthogonality gives $|A|=9$. An element centralizing $A$ acts on the preimage by a character of $A$, realized by commutation with a lift from $A$. Removing this lift leaves a scalar. Thus the quotient embeds in $\mathrm{SL}_2(3)$ and acts irreducibly on $A$ by minimality. It contains an element of order four. A unique Sylow three fixes a line preserved by the subgroup, two distinct ones generate by the opposite transvections, and a $2$-subgroup without order four is scalar. The preimage of this cyclic four splits over $A$ and gives the excluded section. Hence the representation permutes three lines transitively, so cubic induction applies. For reducible restrictions use the result on each constituent.

Finally go up a prime cyclic tower to the first loss of cuspidality. The cusp immediately below is cyclic induction of a character in a step of degree equal to the rank. Its Weil induction is irreducible and splits on $W_L$ by normality. Return one cyclic step at a time. Invariance of the upper cusp implies invariance of the Weil representation by the uniqueness just proved. Extend by a unitary intertwiner, rescaling it so that the required power equals the action of the corresponding group element. The lower representation has a strong match by the preceding paragraphs. Its match and the original lower cusp have the same cuspidal change, hence differ by a character of the step. Correct the Weil extension by that character. At the end restrict to each intermediate Weil group and apply the same matching argument.
\end{proof}

The exclusion in the ternary assertion concerns only the single-weight case. It may be omitted given weak matching for the primitive solvable threes that arise. We separate the inputs for such a statement in \S6.

\section{Strong transfer}\label{sec:3}

\subsection{Local comparison and the symmetric quartic}\label{subsec:3.1}

Suppose we compare two semisimple local prescriptions on $E=L^H$ which agree in all completions of the fields $L^{H_i}$. If the conjugates in $H$ of the $H_i$ cover $H$, the prescriptions agree on $E$. In fact at a fixed completion of $L$ with decomposition group $D\le H$ the local subgroups are the preimages of $D\cap hH_i h^{-1}$, with $h$ running over $D\backslash H/H_i$. Taking local conjugates covers every element, including its auxiliary $\mathrm{SL}_2$ coordinate. Equality of characters gives the assertion by semisimplicity. The same argument applies to prescribed twists.

For quartics with closure group $A_4$ we use \cite[Propositions 3.2 and 3.7]{Wa}, including their degenerate cases. This input uses the exterior square on $\mathrm{GL}_4$. The later primitive ternary theorem in \cite[\S4]{Wa} is unnecessary here.

Now let the closure group be $S_4$, $H=S_3$ fixing the fourth letter, $a=(12),b=(34)$ and $D$ the order-eight stabilizer of the partition into these two pairs. Write
\[
E=L^H,\quad Q=L^{A_4},\quad M=EQ,\quad
 T_0=L^D,\quad U=L^{\langle a\rangle}.
\]
Thus $M/Q$ is an $A_4$ quartic and $M/E$ quadratic. The field $U$ is reached from $T_0$ by two quadratics using $\langle a,b\rangle$ and is cubic over $E$.

For a binary cusp with cuspidal change to $L$, change to $M$ through $Q$ and descend to $E$. The change to $U$ of the descent and the change through $T_0$ agree over $L$. The quadratic character of $M/E$ pulls back to the character of $L/U$. The fibre theorem therefore allows agreement on $U$ by one twist, preserving the agreement on $M$. Use the cover of $H$ by $A_3$ and the transposition subgroups.

If the change to $L$ splits, Lemma 2.2 gives the required Weil representation. Its restriction to $W_E$ is irreducible. With two weights their permutation is sign, still transitive on $H$. With one weight the projective group is a noncyclic quotient of $S_4$ and hence $S_3$ or $S_4$. The point stabilizer maps onto a nonabelian group in either case, whereas a reducible unitary binary representation has abelian projective image. This includes two equal characters at the top. Thus the binary change is always cuspidal.

Let $\theta$ be a unitary character of $E$. For irreducible four-dimensional Weil induction the tests of \S2.4 are
\[
\Lambda_F(s,\operatorname{Ind}\theta\times\tau)
       =\Lambda_E(s,\theta\otimes\tau_E),
       \qquad \operatorname{rank}\tau=1,2 .
\]
For rank two the right side is entire by the binary result just proved. In rank one a pole up to a shift would extend $\theta$ to the base. This proves strong cuspidal induction. For reducible induction a line gives a twist of the permutation module. Its standard three is induced from the stabilizer of a nontrivial weight of the normal Klein four. Those three distinct weight lines have stabilizers of index three. Use \S2.5. Otherwise there are two irreducible twos, split into characters on $W_L$, so \S2.6 gives their strong matches.

For ternary change the tests over $E$ are Rankin--Selberg tests against these inductions over $F$. The only possible pole up to shifts is for a twist of the standard three just treated, whose restriction to $H$ is the sum of one and the usual two. Every other input gives a cusp. A quartic with an intermediate field is a pair of quadratic steps. This proves the tower assertion by change of each constituent, including the lower ranks after a split.

\subsection{The stabilizer comparison}\label{subsec:3.2}

Induct on the order of the closure for the hereditary assertions of Theorem A. Refine the field extension into steps with no intermediate field. A faithful closure for such a step is a section, and a proper section of smaller order is covered by induction. Thus we may take a primitive action with $E=L^H$. A minimal nontrivial normal subgroup $N$ is elementary abelian and transitive, hence regular. We have $G=N\rtimes H$ with $H$ acting faithfully irreducibly. The case $H=1$ is cyclic. In the binary and unrestricted ternary assertions handle a noncuspidal top by Lemma 2.2.

Suppose the top is cuspidal. For every $B<H$ there is a strong change $\pi[B]$ from $F$ to $L^B$ through $L^{N\rtimes B}$. Both closure groups are smaller, the first of order at most $|H|$ and the second contained in $N\rtimes B$. Changes from $E$ to $L^B$ also use smaller groups. All these changes are cuspidal if their further change is the cusp at the top.

Choose $J\triangleleft H$ of prime index $\ell$. The invariant $\pi[J]$ descends to a cusp $\Pi$ over $E$. Write $\Pi[B]$ for its change to $L^B$. Over $L^{B\cap J}$ it agrees with $\pi[B]$ by transitivity. Consequently
\begin{equation}
\label{eq:3-1}
\Pi[B]=\pi[B]\otimes\delta_B,\qquad
 \delta_B\in\widehat{B/(B\cap J)}.
\end{equation}
The characters in (3.1) are unique because a nontrivial self-twist would force a split on the way to $L$. Thus they commute with restriction and conjugation. When $H$ is noncyclic, one character of $H/J$ accounting for all the $\delta_B$ suffices. Remove it from $\Pi$ and apply the local cover by cyclic groups.

There are three ways to produce the character.

\begin{enumerate}
\item If a Sylow $\ell$-subgroup is proper, correct on it using its surjection to $H/J$. This corrects every conjugate. For $h\notin J$ its $\ell$-part in $\langle h\rangle$ still generates the quotient, so the correction works on $\langle h\rangle$.
\item If $\ell$ is prime to the rank, correct the determinant by a unique twist from $H/J$. The discrepancy in central characters factors through that quotient by class field theory. Now every $\delta_B$ has trivial power of degree the rank.
\item If no pair generates $H$, put $f(h)=\delta_{\langle h\rangle}(h)$. The group generated by any pair is proper, so the function is multiplicative and trivial on $J$.
\end{enumerate}

For $\mathcal B,\mathcal C$ a nontrivial stabilizer forces translation characteristic $p=2,3$ and has only the small primes. Indeed every other prime $q\mid |H|$ gives $(p,q)$ by a nontrivial constituent. A normal $p$-subgroup acts trivially by the fixed-space argument. A cyclic stabilizer or the remaining prime-power stabilizer thus has order prime to $p$. At $p=3$ it has exponent at most two, hence is cyclic of order two by faithful irreducibility. At $p=2$ it has exponent at most three. An abelian such stabilizer is cyclic by its embedding in the multiplicative group of a finite field. These steps are the cubic and $A_4$ quartic. In rank two the determinant handles the nonabelian case. In rank three a remaining two-generator stabilizer is exactly $T$ on the six-space by \S2.2. This is excluded in $\mathcal C$. This proves the first two assertions of Theorem A.

\subsection{Detecting a quadratic determinant}\label{subsec:3.3}

Suppose $G=N\rtimes H$ is solvable, $J\triangleleft H$ has index two and $\eta$ is the sign of $H/J$ inflated to $G$. Put $E=L^H$, $M=L^J$, $\epsilon=\eta_E$ and $C(g)=\#(G/H)^g$. Suppose strong binary change of $\pi$ is available to $M$. We use either of the following assumptions.

\begin{itemize}
\item $C(g)=1$ whenever $\eta(g)=-1$.
\item $N$ is abelian and strong change of $\pi$ is available to $F_\lambda=L^{N\rtimes H_\lambda}$ for each stabilizer of $\lambda\in\widehat N$.
\end{itemize}

\setcounter{theorem}{0}
\begin{proposition}\label{prop:3.1}
There is a binary descent to $E$ with the prescribed determinant and the prescribed adjoint at every place. Thus every twist of the adjoint of such a $\pi$ has strong change.
\end{proposition}

\begin{proof}
A split at the top is covered by Lemma 2.2. Otherwise choose a cyclic descent $\Pi$ of $\pi_M$ to $E$. Its determinant discrepancy is trivial or $\epsilon$. Assume the latter. At an unramified inert $w$ over $v$ put $A$ equal to the Satake matrix of $\pi_v$ raised to the residue degree $f_w$, and $T_w$ equal to that of $\Pi_w$. Their squares agree up to conjugacy and their determinants have opposite signs. For every odd $j$,
\begin{equation}
\label{eq:3-2}
|\operatorname{tr} T_w^j|^2=4-|\operatorname{tr} A^j|^2.
\end{equation}
Indeed the ratio of eigenvalues is negated up to inversion, and unitarity identifies the squared norm of the trace with $2+u+u^{-1}$ for the powered ratio $u$. This argument permits complementary series.

Write $R(\sigma,\epsilon)$ for the good product of the endomorphism function of $\sigma$ divided by its $\epsilon$ twist. In its logarithm the coefficient at $(\mathrm Nv)^{-ms}$ from $w$, multiplied by $m$, vanishes unless $f_w\mid m$, when it is
\[
f_w(1-\eta(g^m))|\operatorname{tr}T_w^{m/f_w}|^2,\qquad
 g=\operatorname{Frob}_v .
\]
A nonzero weight requires the odd power in (3.2). The sum of these lengths over $f_w\mid m$ is $C(g^m)$. Under the first assumption we obtain
\begin{equation}
\label{eq:3-3}
R(\Pi,\epsilon) R(\pi,\eta)
       =\left(\frac{\zeta_F^S}{L_F^S(\eta)}\right)^4.
\end{equation}
Both cusps remain cuspidal upstairs, so at one the two orders of pole in (3.3) are two and four. This is impossible.

Under the second assumption use the permutation identity
\begin{equation}
\label{eq:3-4}
C=\sum_{[\lambda]\in H\backslash\widehat N}
        \operatorname{Ind}_{N\rtimes H_\lambda}^G\widetilde\lambda,
\end{equation}
where the character is extended trivially on the stabilizer. The Fourier vectors on $N$ prove (3.4). Replace the second ratio on the left of (3.3) by the product over the indicated orbits of the endomorphism functions of $\pi_{F_\lambda}$ twisted by $\widetilde\lambda$, divided by those twisted by $\widetilde\lambda\eta$. Use the same product of character ratios on the right. The cycle calculation gives weight $C(g^m)(1-\eta(g^m))$ on both sides. The sole pole contribution in either new ratio is from the trivial weight and trivial twist. Indeed the nontrivial characters on $N$ survive the $\eta$ twist, and every relevant self-twist would split the cuspidal top. This is the same contradiction.

For either choice of determinant-correct descent, write $R,S$ for the desired and obtained local parameters. Their restrictions to the group over $M$ agree and every element $x$ has square in that subgroup. Hence
\[
\operatorname{tr}\operatorname{Ad}S(x)=1+\operatorname{tr}S(x^2)/\det S(x)
                          =\operatorname{tr}\operatorname{Ad}R(x).
\]
This includes monodromy. Moreover an intertwiner $U$ on the adjoints, in orthonormal bases for the trace form, can be multiplied on the right by a polynomial inverse square root of $U^tU$ since that matrix commutes with the source. Interpolation on the Jordan blocks gives such a polynomial. Negate if needed to obtain an element of $\mathrm{SO}_3(\mathbb C)=\mathrm{PGL}_2(\mathbb C)$. Lifting gives local equivalence up to a quadratic character. There is still a separate local sign at each place.
\end{proof}

\subsection{Essentially self-dual threes}\label{subsec:3.4}

If $\Sigma^\vee=\Sigma\otimes\chi$ with central character $\omega$, then $\chi^3=\omega^{-2}$. Put $\mu=(\chi\omega)^{-1}$. We have $\mu^2=\chi$ and $\mu^3=\omega^{-1}$. Thus $\Sigma\otimes\mu$ is self-dual with determinant one. By \cite[Theorem A]{RAd} it is $\operatorname{Ad}\pi$ for a binary cusp. We use the all-place adjoint of \cite{GJ} and the criterion that this adjoint splits precisely for dihedral input.

If $\Sigma_L$ splits, the binary input splits or becomes dihedral. In the latter case adjoin its inducing quadratic field and all conjugates over $F$. The enlargement over $L$ is elementary abelian, so the resulting Galois group over $F$ is still solvable. Lemma 2.2 in rank two gives actual binary change to every required field. Take adjoints and undo $\mu$. This step avoids requiring unrestricted binary transfer in $\mathcal O$ after a ternary split.

Otherwise repeat \S3.2 on the original ternary input. All intermediate changes stay cuspidal and preserve essential duality. Before changing the descent to any lower stabilizer field, normalize it to satisfy the same duality over $E$. For odd $\ell$, in $\Pi^\vee=\Pi\otimes\chi_E\eta_0$ with $\eta_0$ a character of $H/J$, twist by the unique square root of $\eta_0$ there. For $\ell=2$ fix the determinant, which singles out the descent and forces duality by comparing to $\Pi^\vee\otimes\chi_E^{-1}$. At odd index the square of each comparison character is a self-twist and therefore trivial. At two its cube is trivial. Thus noncyclic $H$ is settled in full.

For cyclic $H$ the section test for $\mathcal O$ at $p=2$ leaves $C_3$, giving the alternating quartic. At $p=3$ it leaves $C_2,C_4$. In the latter case $N=\mathbb F_3^2$ and the square acts by $-1$. Every element with odd complement exponent has exactly one fixed point. Over $L^{N\rtimes J}$ the step to $M$ factors into two cubics using a $J$-stable line. Proposition 3.1 applies. At $p\ge5$ there remains just inversion on a line, with $M=L$ and again one fixed point. This proves Theorem A. $\square$

For comparison $C_8$ acting on $\mathbb F_3^2$ leaves a $C_4$ stabilizer after the first quadratic reduction. The conclusion concerning the adjoint in Proposition 3.1 does not supply the linear change required to repeat its proof.

\subsection{What can be gained by an auxiliary tower?}\label{subsec:3.5}

Proposition 3.1 permits a variable number of fixed points. There is a group-theoretic limit to applying it using Theorem A alone on the auxiliary field. Suppose $N$ is abelian and $M/F$ is reached by \textbf{any} tower of steps with closure groups in $\mathcal B$. Then the effective closure group of $E/F$ already lies in $\mathcal O$.

To see this, intersect the subgroup chain for the tower with $P\rtimes J$ for each Sylow $P$ of $N$, of prime $p$. The intersections contain $J$ and have the form $P_i\rtimes J$. Each successive faithful group on cosets belongs to $\mathcal B$, since restricting the original action to a subgroup and then one orbit gives a section. By commutativity of $P$ this group is $(P_i/P_{i+1})\rtimes J_i$ with $J_i$ the effective image. Put $J_P$ for the image on $P$. The kernel from $J_P$ to the product of the $J_i$ is a $p$-group. Indeed it is unipotent on the filtration induced on $P/pP$ and the Frattini kernel is a $p$-group.

If $p\ge5$, each $J_i$ is a $p$-group by faithfulness and the direct product test, hence so is $J_P$. For $p=2,3$ the $J_i$ have only the small primes. At the other small prime $q$ their Sylows have exponent dividing $q$, since a normal $q$-subgroup of the faithful affine group would centralize the translations. The same exponent bound holds in $J_P$ by the kernel assertion. Each $p$-element of $J_i$ has $p$th power in $O_p(J_i)$. The preimage in $J_P$ of the product of these cores is a normal $p$-group. It follows that $P\rtimes J_P$ belongs to $\mathcal B$ in all cases.

Let $H_P$ be the image of $H$ on $P$. The index of $J_P$ in it is at most two. For small $p$ the Fitting subgroup of $P\rtimes J_P$ is characteristic there and contains all twelfth powers of $P\rtimes H_P$. For large $p$ the latter is a $p$-group by a quotient of order at most two. Thus each $P\rtimes H_P$ belongs to $\mathcal O$. This class is closed under products by its structural description. The effective group $N\rtimes(H/C_H(N))$ embeds in their product, proving the limit. The argument places no restriction on obtaining the auxiliary transfer by a different method.

\section{The two binary lifts}\label{sec:4}

\subsection{Descending an odd-dimensional pair}\label{subsec:4.1}

Let $K/F$ be $A_5$-Galois and $L/F$ solvable Galois. They are disjoint by simplicity. Choose finite lifts $r_1,r_2$ of the two projective embeddings by Tate's theorem. In the totally real case of Theorem B each complex conjugation has order two and nonscalar image, hence determinant $-1$. Apply \cite[Th\'eor\`eme 0.3]{PS} separately. Initially we need only matches for both lifts on restriction to $L$. These follow from matches over $F$ by cyclic change and the pole test.

The two adjoints upstairs are distinct self-dual determinant-one cusps matching the ordinary threes. They descend uniquely with these attributes to every $E$ between $F$ and $L$. To see uniqueness first, compare two such descents along a prime cyclic tower in reverse order. At each step a discrepancy character has cube one by determinants and square one by self-duality and absence of a self-twist through the step. For existence the cusp already obtained is invariant at the next step, since the automorphisms lift to $L$ and uniqueness over the current field applies. Descend and correct by the square root as in \S3.4 at odd index, where the remaining quadratic determinant must be trivial. At two fix the determinant first. Denote the assigned cusps by $A_i(E)$. The argument works unchanged in any odd rank with the same top hypotheses.

Write $A_i(E)=\operatorname{Ad}\Pi_i$ and $\delta_i=\det\Pi_i$ using \cite{RAd}. Form the isobaric transfers
\[
X_i=\operatorname{Sym}^3\Pi_i\otimes\delta_i^{-1},\qquad
 B_i=\operatorname{Sym}^4\Pi_i\otimes\delta_i^{-2}
\]
using \cite{KS,Ki,RS}. Their changes and the corresponding powers of the changes agree at good places and thus as isobaric representations. Over $L$ each $\Pi_i$ is cuspidal by its adjoint and is a twist of the supplied binary match by \cite[Theorem 4.1.2]{Ra}. The five roots $1,u,u^{-1},u^2,u^{-2}$ for the ratio $u$ give the ordinary five upstairs. It is irreducible by the character values $5,1,-1,0,0$ on class sizes $1,15,20,12,12$. The two fifth-rank forms are cuspidal and equal on $E$ by the odd-dimensional uniqueness, giving a common $B$.

\subsection{Aligning the cubes}\label{subsec:4.2}

On the common binary cover $\mathrm{SL}_2(5)$ the two determinant-one models have equivalent symmetric cubes. For a lift of order five the traces are the roots of $t^2+t-1$ and $t^3-2t=-1$. At the odd lift of order three both traces equal $-1$, and above involutions both vanish. Central negation reverses the cubic traces. Their squared character norm is $(16+20+24)/60=1$. The finite lifts differ from these models by individual scalars on each group element, so the intertwiner works up to a character. The comparison character is finite by determinants. Any self-twist of either cube is trivial, since testing on scalars makes it factor through the perfect group $A_5$. By Chebotarev and the pole test the same assertions hold for the automorphic cubes over $L$ and their Hecke twists.

If cusps $X,Y$ on $E$ have cuspidal changes to $L$ which differ by a twist and $Y_L$ has no self-twist, then $X,Y$ differ by a twist. Indeed a self-twist below each cyclic step would be trivial upstairs and split the change. Thus the comparing character is unique and invariant at each step. Extend across the cyclic quotient and use the fibre theorem to correct the extension. Repeating proves the assertion.

Since $X(\Pi\otimes\lambda)=X(\Pi)\otimes\lambda$, retwist $\Pi_2$ to get $X_1=X_2=X$. Comparing $X^\vee=X\otimes\delta_i^{-1}$ gives $\delta_1=\delta_2=\delta$. The product $\Pi_1\boxtimes\Pi_2\otimes\delta^{-1}$ exists by \cite[Theorem M]{Ra}. At each good power write $a_i$ for the adjoint traces, $b_i$ for the binary traces and $d$ for the common determinant there. Then
\begin{equation}
\label{eq:4-1}
\operatorname{tr} X=(a_i-1)b_i,\qquad b_i^2/d=a_i+1,\qquad
 \frac{b_1b_2}{d}=\frac{(a_1+1)(a_1-1)}{a_2-1}.
\end{equation}
The last formula applies when $a_2\ne1$. For the ordinary pairs $(3,3),(-1,-1),(0,0)$ and the two orderings of the roots of $t^2-t-1$, the right side of (4.1) is $4,0,1,-1$, respectively. These are precisely the traces of the permutation complement on five letters. All powers determine the local polynomials. When $G\in\mathcal O$ and the initial matches are over $F$, Theorem A supplies the actual ordinary threes over every $E$. This proves Theorem B(1). It identifies neither binary sign separately.

\subsection{Recognizing the joint classes}\label{subsec:4.3}

For arbitrary solvable $G$ and only the top matches, write $x,y$ for the two assigned adjoint traces at a good power. They are real in $[-1,3]$ since a further power agrees with the finite top. The common five and cube give
\[
b=x^2-x-1=y^2-y-1,\qquad
 (x-1)^2(x+1)=(y-1)^2(y+1).
\]
For $x\ne y$ these force $x+y=1,xy=-1$. Consider the ratio of good products
\begin{equation}
\label{eq:4-2}
U=\frac{\zeta_E^2 L(A_1)^2L(A_2)^2L(A_1\times A_2)^4}{L(B\times B)^2}.
\end{equation}
The degrees in (4.2) are both $50$ and the pole orders at one are both two. Its log coefficient before division by the power index is $2+2(x+y)+4xy-2b^2$. It vanishes on the distinct pair and equals $2(x+1)x^2(3-x)$ on the diagonal. Hence it is nonnegative. The limit from the right at one is finite. There are only finitely many possible traces since the orders upstairs divide $30$ and the degree to the top is bounded. The offending first powers therefore have summable support. Each listed pair determines its spectra $1,u,u^{-1}$, and all its powers are listed too.

Under $\mathrm{RZ}(KL)$ the list holds at every good power. Indeed by the cyclic restriction argument of \S7, $L_L(B_L\times B_L)$ has no real zero in the interval in question. Down each cyclic step it is the product of the lower Rankin functions with all twists through the step, all holomorphic there. Thus the denominator of (4.2) is nonzero there. Lemma 7.1 applies to (4.2). The assignment to actual Frobenius elements is a further question, treated in \S8.

\section{Primitive factors and symplectic planes}\label{sec:5}

\subsection{Factorization over the inducing field}\label{subsec:5.1}

A finite irreducible is \emph{primitive} if its space has no transitive decomposition into proper summands permuted by the group. Every irreducible is induced from a primitive irreducible of a subgroup by successive refinement. For an extension of group $G$ we call the primitive factors \emph{matched} when the required cusps exist over the fields $L^J$ of the actual inducing subgroups $J\le G$. A trivial inducing character would give a trivial constituent by reciprocity.

Let $\psi$ be primitive on $J$ with solvable projective image $\Gamma$. An abelian normal subgroup acts by scalars and any normal subgroup acts homogeneously, since its isotypic spaces are permuted. These assertions apply also to a primitive projective action by taking its finite inverse image in a special linear group.

Put $X=\operatorname{Fit}(\Gamma)$ and $H=\Gamma/X$. On $Z=Z(X)$ scalar commutators define a perfect alternating pairing. Indeed the radical is invariant and its preimage acts by commuting matrices, hence by scalars. Commuting lifts of elements of $X$ against lifts of $Z$ gives a homomorphism $X\to\widehat Z$ which is an isomorphism on $Z$. Its kernel is a direct factor, necessarily trivial since a nontrivial nilpotent group has nontrivial center. Thus $X=Z$, and the pairing on all of $X$ is perfect. No nonzero invariant subgroup can be isotropic, by the same commuting-matrix argument. The primary parts $X_p$ are elementary, since for exponent $p^a$ with $a>1$ the last nonzero multiples by $p^{a-1}$ would be isotropic. Each is a symplectic space and an orthogonal sum of simple nondegenerate modules, by splitting off a minimal submodule and repeating. The action of $H$ on their product is faithful by self-centralization.

On one irreducible constituent of the preimage of $X$, each nonscalar element has trace zero by conjugation with an element pairing nontrivially with it. Orthogonality gives degree $\sqrt{|X|}$. The $|X|$ matrix lines are independent by their distinct conjugation characters. Each nondegenerate subspace gives a full matrix algebra of size the square root of its order, since its span is a twisted group algebra with scalar center. Orthogonal subspaces commute. Innerness of automorphisms of full matrix algebras gives projective tensor factors for invariant subspaces and permuted factors for permuted subspaces. The remaining commutant gives a projective multiplicity module for $H$. It and every individually invariant factor are irreducible and primitive, since a decomposition in a factor gives one in the tensor product. A nilpotent projective group has only primitive lines. For example apply the same argument to its full projective Fitting group, where every line in a nonzero primary space would be invariant and isotropic.

If two projective factors of coprime dimensions have a genuine tensor product, choose representative matrices realizing that product exactly. The two multiplier classes are inverse and are killed by the respective dimensions by taking determinants. B\'ezout gives inverse scalar rescalings making both linear on $J$. In general one may instead lift each over the absolute Galois group by Tate and retain the residual finite scalar character. The distinction matters when the linear field is prescribed.

\subsection{Two or three permuted factors}\label{subsec:5.2}

A pair of binary matrix algebras, even if exchanged, gives an action by orthogonal similitudes on their tensor product. Indeed the tensor of the two area forms is symmetric and preserved up to scalar by product maps and by the swap. Apply \cite[Theorem A]{RGO} for a solvable finite linear image. For one plane use Langlands--Tunnell. A slot over its stabilizer is irreducible whenever the matrices of the underlying symplectic space already span its full algebra.

For two labelled slots with matches use Rankin--Selberg, putting any residual scalar on one factor. For two exchanged slots use quadratic tensor induction from a lift over the stabilizer field. For three transitively permuted binary slots use cubic tensor induction from the field of one slot, possibly nonnormal. In both cases identify the algebras by coset representatives. Each group element permutes them and acts by the stabilizer multipliers. These operations determine the entire matrix up to scalar. Thus a given linear representation with this projective action differs from tensor induction by a character $\eta$ of the base.

The diagonal embedding of id\`ele classes of the base into those of the slot field has closed image. It is injective by intersection with principal id\`eles, is closed on norm-one classes by compactness and raises positive moduli to the extension degree. Extend $\eta$ to a unitary character of the slot field by character extension for locally compact abelian groups. Twist the slot cusp by this character. On good Frobenius cycles the resulting scalars multiply to the value on the diagonal base uniformizer, giving just $\eta$. For a quadratic orbit use the open-strip holomorphy in \cite[Theorem 4.3]{GS}, using the stabilization of the twisted trace formula \cite{MW} as in that paper. For a cubic orbit use \cite[\S2, Proposition 2.3]{Ik}. The central character on the diagonal has finite order because the original determinant and the restricted twist do. The three-fold tensor in that theorem includes the action permuting the embeddings of a cubic field. The local factors removed have holomorphic reciprocals in the open strip. Now \S2.3 proves entireness for the nontrivial irreducible. In particular the cubic assertion works for any matched binary slot, including a totally odd icosahedral slot over a totally real cubic. The resulting eight is a linear lift of a projective tensor. It cannot in general be regarded as an ordinary representation of an $A_5$ wreath product, since an individual $A_5$ has no binary linear lift on the group itself.

\subsection{Three and four planes}\label{subsec:5.3}

\setcounter{theorem}{0}
\begin{theorem}\label{thm:5.1}
For $G\in\mathcal B$ let $d_2$ be the $2$-part of the degree of a nontrivial irreducible. Its Artin function is entire if $d_2\le8$, or if $G\in\mathcal C$ and $d_2\le16$. There is no degree restriction if the Sylow three of $B_0/D_{B_0}$ has order at most nine.
\end{theorem}

\begin{proof}
The direct factors at the larger primes have monomial irreducibles by the primitive argument for nilpotent groups. Ordinary induction removes them, retaining a scalar twist throughout \S5.2. The primitive degree on the small group divides the original degree. Its projective image is again in $\mathcal B$.

First $X_3=0$. Indeed every effective action on a simple constituent has elementary abelian Sylow two by exclusion of $(3,4)$. A faithful simple symplectic module in characteristic three for a small group with this property is impossible. The $3$-core is trivial by the fixed-vector argument. Decompose into signs for the normal $2$-core. They are orthogonal, hence nondegenerate and simple for their respective stabilizers by transporting submodules. More than one sign gives a smaller counterexample. A single sign makes the $2$-core central, so self-centralization forces the whole group to be elementary abelian of exponent two. Its simple modules are lines, a contradiction.

Thus $X=X_2$ and \S2.2 applied to $\Gamma$ gives $H=P\rtimes D$ with $P$ of exponent dividing three and $D$ elementary abelian of exponent dividing two. The projective multiplicity group is a quotient of $H$. By the same exclusion its normal $3$-group dies and the remaining $2$-group gives a line. Hence $\dim\psi=2^r$ with $\dim X=2r$. In $\mathcal C$ the group $P$ is abelian. For the order-nine assertion, intersect the inducing subgroup first with $O_3(B_0)$, which dies projectively, then with the normal $2$-core modulo it, whose image lies in $X$. Thus $H$ is a section of the $H$ in \S2.2 for $B_0$, giving $|P|\le9$.

For elementary abelian $P$ we give the plane argument for any $2$-group $D$ complementing it. In each simple summand decompose the nontrivial weights of $P$ over $\mathbb F_4$ into inverse pairs. A trivial weight would make the summand a trivial line. The stabilizer in $D$ of a pair acts semilinearly on its binary isotypic space, viewed over $\mathbb F_4$ via the action of a primitive cubic scalar. It fixes a nonzero vector by counting orbits. Its $\mathbb F_4$-line and the translates give one binary plane per pair in the orbit, spanning by simplicity. They are orthogonal, hence nondegenerate. Different simple summands cannot share a pair. Mapping the fixed vector to the other fixed vector with the same scalar convention gives an equivariant isomorphism on the pair, preserving the unique nonzero alternating form. Transporting by $D$ would yield an invariant isotropic graph. In particular $r\le(|P|-1)/2$.

At most two planes give matched factors by \S5.2. Three give a fixed plane and stable pair. Four give two stable pairs or a transitive $2$-group on four letters, in which a maximal subgroup over a point stabilizer gives two exchanged blocks. Apply \S5.2 to these factorizations.

If $P$ is nonabelian and $r\le3$, it embeds in $\mathrm{Sp}_{2r}(2)$. By counting symplectic bases the $3$-parts for $r=1,2,3$ are $3,9,81$. In dimension six the independent rotations of three planes and their cyclic permutation form a Sylow three containing an element of order nine. Hence $P$ has order $27$ and equals $T$. The action of $D$ on $T/Z(T)$ preserves a line by diagonalization. Its preimage $A$ is elementary of order nine and normal in $H$. The nontrivial part for the center has dimension at least six by the eigenvector argument in \S2.2, hence exhausts $X$. A noncentral element of $A$ has three eigenspaces over $\mathbb F_4$, cycled by a generator modulo $A$. They give distinct orthogonal binary planes permuted transitively by $H$. The cubic argument of \S5.2 concludes.
\end{proof}

\section{Detection at a finite place and sectional ranks}\label{sec:6}

\subsection{The primitive three}\label{subsec:6.1}

The primitive ternary projective groups in \S2.6 are $V\rtimes S$ for $V=\mathbb F_3^2$ and $S=C_4,Q_8$ or $\mathrm{SL}_2(3)$. Indeed an irreducible $2$-subgroup lies in $Q_8$ and is larger than its center. The transvection argument gives the other case. For splitting, any lift of the central $-I$ squares into $V$ and fixes its square, hence is an involution. All such lifts are conjugate by $V$ since two is invertible there. Its centralizer maps isomorphically onto $S$.

\setcounter{theorem}{0}
\begin{lemma}\label{lem:6.1}
A finite primitive solvable three has a strong match if a finite decomposition group of the projective field contains $V$.
\end{lemma}

\begin{proof}
Write $P$ for the projective field, $D=P^V$. Suppose first that $S\le Q_8$ and choose an ascending chain $S_i$ from $1$ to $S$ of successive index two. Put $D_i=P^{V\rtimes S_i}$. Over $D$ the plane preimage acts irreducibly by its matrix basis. The preimage of a line in $V$ is abelian and normal there, so induction of a character through a cyclic cubic gives its cusp. At the chosen finite place of $D$ the local image still has all nine projective lines. Its Weil representation is irreducible, hence the local cusp is supercuspidal.

Descend across $D_{i-1}/D_i$ by invariance, fixing the determinant by odd rank. This determinant has finite order, so the descent is unitary. At the place below the chosen one local restriction back to $D$ is irreducible, so the descent has a discrete component. Apply \cite[Theorems 1.2 and 1.3]{Ga} to obtain its unitary isobaric weak adjoint. Over $D$ the finite adjoint consists of the eight distinct nonidentity weights of $V$. The action on these weights is free for every $S_i$. Their orbit inductions are cusps, by successive cyclic induction with distinct conjugates. In the list over $D_{i-1}$ every constituent is exchanged with another by the next involution. The change of the weak adjoint to $D_{i-1}$ equals this list by good factors. No invariant cusp occurs there. Every pair must therefore be the change of its unique cyclic induction. This identifies the entire adjoint over $D_i$ at good places.

At a good place nonsplit in this quadratic step the squares of the desired and obtained spectra agree. The projective Frobenius is conjugate to an element of order $d=2$ or $4$ in $S_i$ by freeness on $V\setminus0$. Its endomorphism trace is one, since it fixes only the scalar matrix line. Thus both traces have modulus one. Divide both lists by a common scalar making the target a list in $\mu_d$. Equality of squares puts the descent there too. For $d=2$ the determinant distinguishes the two possible sign counts. For $d=4$ the squares prescribe the real and imaginary totals. The unit Gaussian trace is real or imaginary according to their parity, and reversing its sign changes one sign in the spectrum and the determinant. This proves equality. At split primes it is already known. Lemma 2.1 finishes each step.

For the full group use the quartic comparison of \cite[\S4]{Wa}. The field $R=P^{V\rtimes\{\pm I\}}$ has group $A_4$ over the base. Let $D'$ be its cyclic cubic and $E'$ a quartic fixed by a subgroup of order three. Over $D'$ the complement is quaternionic and the local condition persists by intersection. Over $E'$ the cyclic complement of order six preserves a line of $V$. The preimage of this line in the linear image is abelian, normal in the restricted group and nonscalar. Its three weight lines prove monomiality. The two restrictions and the one to $R$ are irreducible because they contain the plane projectively. Descend from $D'$ and change to $E'$ by \cite[Proposition 3.7]{Wa}. The result and the monomial cusp agree over $R$. A character of $R/E'$ corrects them, and comes from $D'/F$. The corrected descent matches at primes with image of order one or two by splitting in $D'$, and at those of order three by a degree-one prime in $E'$. Use Lemma 2.1 again.
\end{proof}

There are two other ways to supply the primitive three. Under $\mathrm{RZ}(P)$, \S7 supplies the quaternionic and cyclic-four cases. The same quartic comparison then applies. Alternatively, assume cuspidal matches for the generalized tetrahedral cases with projective images $H_{36}$ and $H_{72}$ over the required fields, as in \cite[introduction preceding Theorem 1.1]{Wa}. That route uses the extended adjoint input discussed in \cite[\S\S7.4 and 11.6]{Ga}. The quartic comparison above then supplies the $H_{216}$ case of \cite[Theorem 1.1]{Wa}. Theorem 1.2 of \cite{Ga} has a finite discrete series hypothesis. We used that theorem above only after verifying this hypothesis.

\subsection{Detecting the plane in the original extension}\label{subsec:6.2}

Suppose now the three is \textbf{linear on $J\le G$}. In its linear image let $C$ be the scalars. Cubing lifts of $V$ gives a homomorphism $V\to C/C^3$, since the commutators are scalar of exponent three. It is $S$-invariant and thus zero by irreducibility. Multiplying by scalars, lift a basis to elements of order three. They generate $T$ because their commutator has order three and their images are independent. Take a Sylow three in the preimage of this $T$ in $J$ and lift the two generators into it. Their subgroup maps onto $T$. The hypothesis of Theorem C supplies a finite decomposition group containing that subgroup. Intersect with $J$ and pass to the projective quotient. Its image contains $V$ as required in Lemma 6.1. The hypothesis holds vacuously, for instance, when a Sylow three of $G$ is metacyclic. All its sections are then metacyclic whereas $T$ has exponent three and order $27$. A single decomposition group containing a Sylow three of $G$ also suffices, by conjugating the prime as needed. In that stronger case even an arbitrary projective ternary quotient is detected. The two-generator version requires the indicated linearity.

\subsection{The primitive four and proof of Theorem C}\label{subsec:6.3}

Take a minimal normal subgroup in the projective image. Its preimage acts homogeneously with nonlinear constituent of degree $d$ where its order projectively is $d^2$, by \S5.1. Thus $d=2$ or $4$. If $d=2$ there are two binary factors and the image lies in $\mathrm{GO}_4$. Otherwise the minimal group is a symplectic four-space $V$ in characteristic two. Its centralizer is itself by the matrix basis and the commutator argument of \S2.6. The quotient $H$ acts irreducibly and embeds in $\mathrm{Sp}_4(2)$ of order $720$. Its $2$-core is trivial. A minimal normal subgroup of $H$ has order $3,9$ or $5$.

For order nine faithfulness requires two different inverse pairs of cubic characters, giving two orthogonal planes over $\mathbb F_2$ permuted by $H$. For order three let $c$ generate the subgroup and $b$ be the form. Then $1+c+c^2=0$. Some $v$ has $b(v,cv)=1$, since otherwise polarization would give $c=c^*=c^{-1}$. Its plane and the perpendicular are nondegenerate and $c$-stable. On each the quadratic function $b(x,cx)$ equals one off zero, so their union outside zero is exactly its level one. Thus the two $c$-stable nondegenerate planes are intrinsic and are permuted. Apply \S5.2.

For order five the action is irreducible since $\operatorname{ord}_5(2)=4$. On the preimage of $V$ the tensor square of the four has sixteen distinct weight lines. Indeed the squared scalar character extends to that preimage since it kills commutators, and twisting the dual by this extension gives the same representation by the trace-zero property. Thus these weights form a torsor for $\widehat V$. Of the six in the exterior square at most one is fixed by the five-cycle, since a ratio would be a nontrivial fixed character. Exactly one is fixed by counting modulo five. Normality makes this a line of the whole group with character $\mu$. It gives a nondegenerate alternating tensor by irreducibility, so the image has symplectic similitude type with determinant $\mu^2$.

Twist the exterior square by $\mu^{-1}$. Its symmetric wedge pairing is invariant and the fixed line is nonisotropic. On the orthogonal five-space the distinct weight lines are orthogonal and nondegenerate. They span the dual as weights and the action is by signed permutations of determinant one. This realizes the projective group faithfully, with $V$ the even signs and $H$ a subgroup of the normalizer of a five-cycle containing it. The extension splits by sending a permutation to its sign times its permutation matrix. Thus $H$ is cyclic five, dihedral ten or the full group of order twenty. The last two give the excluded section. The first gives a match by \cite[Theorem 1]{Mar}. This proves the required assertion on fours.

A primitive six has a projective decomposition of sizes two and three by the same minimal normal argument, hence a genuine one on $J$ by coprimality. A primitive twelve gives four and three immediately if the first degree is four or three. For degree two first take the projective six on the multiplicity space, lift it to the finite inverse image in $\mathrm{SL}_6$ and split there. The scalar kernel acts by scalars on each factor, so both projective actions descend to $J$. Combine the twos before using coprimality. Thus the three is linear on $J$ in every case, as required in \S6.2. The two and three give a cuspidal match for the six by \cite[Theorem A]{KS} and the pole count. For twelve the unequal ranks four and three give holomorphy by Rankin--Selberg. Finally ordinary induction from the primitive inducing field handles every imprimitive case. The hypotheses pass to subgroups by intersection and to the required sections as above. This proves Theorem C. $\square$

\subsection{A modular alternating-form test}\label{subsec:6.4}

We record a strengthening allowing large primes. For odd $p$ let $H$ be solvable with elementary abelian Sylow two and $\operatorname{ord}_q(p)$ odd for every odd prime $q\ne p$ dividing $|H|$. Then no simple $\mathbb F_pH$-module has a nondegenerate invariant alternating form. For $p=2$ the same holds for odd $H$ with the same order condition.

First work over an algebraic closure in odd characteristic. Allow $H$ to be a subgroup of such an ambient group and $t$ an element of the same ambient group normalizing $H$, with $t^2=1$. Exclude even a nondegenerate alternating form with
\[
B(hv,tht^{-1}w)=B(v,w).
\]
Induct on $|H|$, the case of a line being clear. Choose a $t$-stable normal subgroup $N$ of prime index $r$ by an eigenline on the dual of an elementary quotient of the abelianization. The restriction of a simple module is simple or has $r$ inequivalent simple summands permuted transitively. Indeed the translates of a simple submodule span and are semisimple. In the homogeneous case an eigenline on the multiplicity space for a generator gives multiplicity one. Twisted duality permutes the summands by an involution. A fixed summand contradicts induction. Thus $r=2$ and two summands are exchanged. In a Sylow two of $\langle H,t\rangle$ containing $t$ choose $h\in H\setminus N$. It is an involution commuting with $t$, hence self-adjoint for $B$. Replace $t$ by $ht$ and $B$ by $B(v,hw)$. The new form is alternating and restricts nondegenerately on each summand, contrary to induction. In characteristic two with odd $H$ and $t=1$ the two-summand case never occurs.

Over the finite field the absolute constituents are a single Frobenius orbit with multiplicity one, by the matrix algebra over the finite endomorphism field. An odd power of Frobenius fixes all eigenvalues of all group elements, since the order modulo $q^a$ divides $q^{a-1}\operatorname{ord}_q(p)$ for $q$ odd and the required two-part is at most two. Traces distinguish absolutely simple modules even in this characteristic. The semisimple quotient of the group algebra has a matrix unit of trace one on one component and zero on every other. Hence the orbit length is odd. Duality commutes with the cycle and must fix every constituent if the module is self-dual. An alternating form would now restrict nondegenerately on each, a contradiction.

Consequently $X_p$ in \S5.1 vanishes for odd $p$ if $(p,4)$ and all $(p,q)$ with $q$ odd and $\operatorname{ord}_q(p)$ even are excluded in $\Gamma$. Apply the lemma to the effective group on a simple summand. Every prohibited prime action would yield the corresponding section by lifting a primary element and dividing by the cyclic kernel. The same conclusion holds at two for odd effective group. Only the actions on the relevant sections enter this test.

\subsection{Sectional rank bounds}\label{subsec:6.5}

Let $B$ be solvable, $A$ abelian normal, $D=B/A$. Write $s_p$ for the largest rank of an elementary abelian $p$-section of $D$. This equals the maximum number of generators required by a $p$-subgroup, by lifting to Sylows and passing to Frattini quotients. Suppose $D\in\mathcal I$ and exclude $(p,q)$ for $p\ge5,q\ge7$ with $\operatorname{ord}_q(p)$ even. This last condition is automatic in $\mathcal O$.

\setcounter{theorem}{1}
\begin{theorem}\label{thm:6.2}
For a realization of $B$ with field $L$ the following statements hold.

\begin{enumerate}
\item If $s_2\le5,s_3\le3$, the primitive degrees over all subgroup fields belong to $\{1,2,3,4,6,12\}$. At $s_2\le3$ the last degree disappears. All nontrivial irreducibles have entire Artin functions, with primitive matching except possibly at twelve, given any one of the ternary inputs of \S\S6.1--6.2. In particular the two-generator hypothesis of Theorem C suffices, as does $\mathrm{RZ}(L)$.
\item Suppose a Sylow three of $B$ is abelian, or $D$ excludes $(3,4)$ and all $(3,q)$ with $q\ge7$ and $\operatorname{ord}_q(3)$ even. For $s_2\le5$ there is primitive matching without any of those inputs or any bound on $s_3$.
\item Under assertion 2 also exclude $D_{14}$ of order fourteen as a section of $D$. At $s_2\le7$ all nontrivial irreducibles have entire functions. At $s_2\le9$ this remains true if $(2,17)$ is excluded and either a Sylow three of $B$ is abelian or $D$ excludes the affine section in Theorem D.
\item Suppose $D\in\mathcal J$ and exclude all $(p,q)$ with $q\ge7$ and $\operatorname{ord}_q(p)$ even. If the Sylow three of $D$ is abelian of rank at most two there is entireness without any sectional bound at two, and with rank at most one there is primitive matching. If $A_4$ is excluded, every subgroup of $B$ is monomial without a condition on its Sylow three.
\end{enumerate}

\end{theorem}

Here assertions 2--4 use no real nonvanishing. In the special case $D\in\mathcal O$ with abelian Sylow three of $B$, the conclusion of assertion 3 holds up to $s_2=9$ without excluding $D_{14}$ or $(2,17)$, since in $\mathcal O$ every Sylow $p$-subgroup for $p\ge5$ is normal in $\Gamma$ and hence kills $X_p$.

\begin{proof}[Proof of assertion 1]
For a primitive block on $J$ its projective group $\Gamma$ is a section of $D$ since $A\cap J$ acts by scalars. In \S5.1 the test of \S6.4 kills $X_p$ for $p\ge5$. In particular five cannot divide $|\Gamma|$ by normality of its Sylow subgroup. Write $\dim X_2=2r$, $\dim X_3=2s$ and $H_i$ for the image on $X_i$. We have $r\le2,s\le1$. Since $H\le H_2\times H_3\le\mathrm{Sp}_4(2)\times\mathrm{SL}_2(3)$ no prime above five occurs. The small group $\Gamma$ belongs to $\mathcal O$.

The first matrix factor has size $2^r$. At $r=2$ there is a preserved unordered pair of planes by \S6.3 in the irreducible case, and by orthogonal splitting otherwise. Thus $H_2$ has a normal elementary abelian $3$-group $P$ of rank at most $r$ with $2$-group quotient, by intersecting with the independent rotations in the plane stabilizer. The same holds at $r=1$ inside $S_3$. A primitive projective module for $H_2$ has degree one or three, the latter requiring rank two for $P$. Indeed the image of $P$ has order one or nine by its perfect pairing, and the quotient gives only a line on the multiplicity space. At $s=1$ the second group is $C_4,Q_8$ or $\mathrm{SL}_2(3)$ by \S6.1 since no stable line is allowed. Its primitive projective degrees are at most two. In the last case restrict to $Q_8$, where a simple twisted group algebra module has degree at most $\sqrt8$, and the remaining quotient is cyclic.

For $K=\ker(H\to H_2)$ there is a section $X_2\times K$ of $\Gamma$. Over $K$ the first projective action centralizes $X_2$ and hence lies in $X_2$ by the matrix centralizer argument. Multiplying by a translation adjusts this coordinate arbitrarily and leaves the projection to $K$ unchanged. The same holds interchanging two and three. Also a cyclic normal subgroup acts projectively trivially on a primitive projective module because its central lift is abelian.

If one primary part vanishes, the preceding degree bounds on the multiplicity space give the assertion. If $r=s=1$ the kernel of $H\to H_3$ lies in $S_3$ and is killed on the primitive multiplicity module by removing cyclic normal groups, first its characteristic $C_3$ if the kernel is $S_3$. The multiplicity degree is at most two. If it is two, $H_3=\mathrm{SL}_2(3)$ and $K$ contains $Q_8$. Indeed $H_3/K$ is also a quotient of $H_2\le S_3$ by the subdirect product description, and the abelianization of $\mathrm{SL}_2(3)$ is $C_3$. The section $X_2\times Q_8$ gives $s_2\ge4$.

At $r=2,s=1$, $K$ must be cyclic, since any noncyclic subgroup of $\mathrm{SL}_2(3)$ contains $Q_8$ and $X_2$ already has rank four. The subgroup assertion follows from the cyclic normalizer of a Sylow three and generation by two distinct Sylow threes. The multiplicity factors through $H_2$. Also $H_3$ cannot equal $\mathrm{SL}_2(3)$, since a cyclic normal subgroup there is central and neither $\mathrm{SL}_2(3)$ nor $A_4$ has normal Sylow three, unlike every quotient of $H_2$. Thus $H_3$ is a $2$-group and the kernel of $H\to H_3$ projects onto a subgroup of $H_2$ containing $P$. The section $X_3\times P$ gives $\operatorname{rank}P\le1$, so the multiplicity is one. This finishes the list. The fours have orthogonal similitude type, including the product of two binary factors. Separate genuine four and three or two and three as in \S6.3, using the ternary input on the actual subgroup. This proves assertion 1.

\textbf{Proof of assertions 2 and 3.} Here $X_3=0$, by commuting lifts from an abelian Sylow three of $B$, or by \S6.4. We have $H\le\mathrm{Sp}_{2r}(2)$ and $O_2(H)=1$ since the module is faithful and completely reducible. At $r\le2$ there is no larger prime. At $r\le4$ the symplectic order divides $2^{16}\cdot3\cdot15\cdot63\cdot255$. Only seven and seventeen can occur above five, each once. An element of order seventeen produces $(2,17)$ and already needs dimension eight.

Exclude seventeen as in the assertion. Put $R=O_{\{2,3\}}(H)$, $P=O_3(R)$. Then $D_R=P$. An element $t$ of order seven centralizes $P$ since the Frattini dimension is at most five and $\operatorname{ord}_7(3)=6$. For $h\in R$ we have $tht^{-1}=hu$ with $u\in P$ by self-centralization. Iteration gives $u^7=1$, so $t$ centralizes $R$. In $H/R$ the $2$-core is trivial and only two and seven remain, by $\mathcal I$. Its Fitting group would therefore be the normal Sylow seven. The preimage $R\times\langle t\rangle$ has characteristic Sylow seven. Inversion would produce the forbidden dihedral section, so $t$ is central. Its nontrivial binary weight orbits have length three and differ from their inverses. Each corresponding isotypic subspace is invariant and isotropic, impossible.

We are reduced to a small projective group. In the second alternative of assertion 2 it is in $\mathcal B$, and the argument of Theorem 5.1 applies with the extra exclusion when $r=4$. In passing to a linear image the larger primes are central scalars. Their central Hall subgroup splits off by Schur--Zassenhaus. All forbidden affine groups here are centerless, so a section of the small linear factor onto any of them would factor through the projective image of its source. Retain the scalar twist as in \S5.2.

If the Sylow three of $B$ is abelian then $O_3(H)$ is the Sylow three by self-centralization and is elementary by $e(\Gamma)\mid12$. A primitive multiplicity module has degree a power of three by restriction to this subgroup with $2$-group quotient. The coprime splitting makes it genuine on $J$. A nontrivial commutator pairing on its three-part is impossible by the abelian Sylow hypothesis. Thus the multiplicity is one. Use the elementary abelian plane argument in \S5.3 with a $2$-group complement. This gives matching through two planes and entireness through four.

\textbf{Proof of assertion 4.} The same filter leaves only $X_2$. The normal Hall subgroup $R$ of $H$ on two and three has Fitting group $P=O_3(R)$, an elementary abelian Sylow three of order at most nine. The Hall complement $Q$ centralizes $P$ since $|\mathrm{GL}_2(3)|=48$, and centralizes $R$ by the same iteration as for seven. Every nontrivial simple binary $Q$-module is non-self-dual. Indeed the Frobenius orbit in \S6.4 has odd length. An absolutely simple self-dual module for an odd group in characteristic two has a symmetric form by Schur. If nonalternating, the square root of its diagonal is an invariant linear form, forcing triviality. The alternating case was excluded in \S6.4. Thus any nontrivial $Q$-isotypic space is invariant under $H$ and totally isotropic. It follows that $Q=1$. We are in $\mathcal B$ projectively and \S5.3 gives at most four planes, or one at rank one. With $A_4$ excluded an element of order three acting on $X_2$ is impossible. Then $R$ is a normal $2$-group and trivial. The argument for $Q$ gives $H=1$, hence $X=0$. Thus every primitive block is a line.
\end{proof}

\section{A comparison on the real axis}\label{sec:7}

\subsection{Boundary phase}\label{subsec:7.1}

The next lemma explains why only an open interval enters the zero assumptions. Compare the exceptional-prime question in \cite{Ca} and the positive Rankin quotient for a cubic complement in \cite{HJ}.

\setcounter{theorem}{0}
\begin{lemma}\label{lem:7.1}
Let $U$ be a ratio of finite functions with meromorphic continuation. Suppose its boundary phase away from zeros and poles satisfies
\begin{equation}
\label{eq:7-1}
\frac{U(1/2+it)}{\overline{U(1/2+it)}}=
       c\,e^{ibt}t^{i\gamma}+o(1),\qquad |c|=1,\quad b,\gamma\in\mathbb R
\end{equation}
as $t\to+\infty$. Remove arbitrary local factors above a finite set $S$ of rational primes, each a quotient of polynomials in $p^{-s}$ with constant term one. Suppose $U^S$ has no real pole above $1/2$ and
\[
U^S(s)=\exp\!\left(\sum_{p\notin S}\sum_{k\ge1}a_{pk}p^{-ks}\right),
 \qquad a_{pk}\ge0,\quad\Re s>1,
\]
with absolute convergence there and absolute convergence for each separate $p$ on the critical line. Then all $a_{pk}$ vanish. In particular if each is a sum of nonnegative contributions from places, each such contribution vanishes.
\end{lemma}

\begin{proof}
Landau's argument applies to the nonnegative Dirichlet series obtained by exponentiation. At a finite real abscissa of convergence where the function were regular, Taylor expansion to the left from a nearby real point on the right and monotone summation would extend convergence across it. Thus we have absolute convergence for $\Re s>1/2$, also for the logarithm by domination. Write $\lambda=k\log p$, $a_\lambda=a_{pk}$ and $m_\lambda=\lambda a_\lambda e^{-\lambda/2}$. The transform
\[
F(z)=\sum m_\lambda e^{-\lambda z}
       =-\frac{(U^S)'}{U^S}(1/2+z)
\]
has at most a simple pole at zero. Write $c_0$ for its residue. Take a nonnegative Schwartz function $\varphi\ge1$ on $[-1,1]$ whose Fourier transform is supported in a sufficiently small neighborhood of zero. Square the modulus of the inverse transform of a smooth bump and scale it to get such a function. On the support, $F(\sigma+it)-c_0/(\sigma+it)$ is bounded uniformly for small positive $\sigma$. Fourier inversion gives, uniformly in $x$,
\[
\sum m_\lambda e^{-\sigma\lambda}\varphi(\lambda-x)
  =c_0\int_0^\infty e^{-\sigma y}\varphi(y-x)\,dy+O(1).
\]
The residue term is bounded by $|c_0|\|\varphi\|_1$. Let $\sigma\downarrow0$. Positivity bounds the mass of any unit interval. In particular
$b_j=\sum_{j\le\lambda<j+1}a_\lambda e^{-\lambda/2}$ is square summable, being $O(1/j)$ for $j\ge1$.

For a finite trigonometric sum and $T\ge1$ we have
\begin{equation}
\label{eq:7-2}
\frac1T\int_T^{2T}\left|\sum d_\lambda e^{-it\lambda}\right|^2dt
 \ll \sum_j\left(\sum_{j\le\lambda<j+1}|d_\lambda|\right)^2.
\end{equation}
Majorize the interval by a scaled translated Gaussian. Its normalized transform at a frequency difference is bounded by $C\exp(-c'T^2(\lambda-\lambda')^2)$. Grouping unit intervals gives a summable majorant in the difference of their indices, proving (7.2). The logarithm on the right half-plane has an almost everywhere boundary limit $L(t)$, by a local branch at every regular nonzero value. Apply (7.2) to tails first at $1/2+\sigma$, then use Fatou. The sum $L_P(t)$ retaining primes at most $P$ and all their powers satisfies
\[
\sup_{T\ge1}\frac1T\int_T^{2T}|L(t)-L_P(t)|^2dt\longrightarrow0 .
\]
Indeed the bound uses only blocks $j\ge\lfloor\log P\rfloor$.

Each omitted rational prime contributes a continuous circle phase of modulus one, since a zero or pole on the circle cancels against its conjugate with the same order. Multiply these phases by $\exp(2i\operatorname{Im}L_P(t))$ and by $e^{-ibt}t^{-i\gamma}$. By (7.1) and Cauchy--Schwarz the averages over $[T,2T]$ approach $c$ up to an error tending to zero with $P$. If any good prime $p_0$ has nonzero logarithm, its circle function
\[
z\longmapsto \exp\left(2i\operatorname{Im}\sum_{k\ge1}
                      a_{p_0k}p_0^{-k/2}z^k\right)
\]
has all Fourier coefficients bounded in modulus by some $q<1$. Equality at one index would force a constant times a monomial. The continuous real phase gives winding number zero and a constant would force all coefficients of the nonconstant analytic logarithm to vanish. The coefficients tend to zero, giving the strict uniform bound.

Approximate each of the finitely many circle functions by trigonometric polynomials, for instance by Fej\'er means. By unique factorization at most one integer tuple has the required total frequency. Every other average tends to zero by integration by parts, also with $t^{-i\gamma}$ present. The possible surviving average has limiting upper modulus at most $q$ for $P\ge p_0$. This contradicts $|c|=1$.
\end{proof}

Equal degrees over $\mathbb Q$ and unitary functional equations give (7.1). Indeed write complex gamma factors as pairs of real ones. Stirling for equal numbers of factors gives the power phase and a limiting unit, and conductor powers give the linear phase. A real difference of sums of shifts gives $\gamma=0$. The lemma is applied below only after checking regularity of the incomplete ratio.

If $\mathrm{RZ}(P)$ holds and $P/D$ is Galois, every Artin factor of this extension has order zero on $(1/2,1)$. For a cyclic subgroup $C$, the Hecke factors over $P^C$ multiply to $\zeta_P$ and are holomorphic on that interval, hence nonzero there. Characters induced from cyclic subgroups span class functions by restriction and reciprocity. Linearity of orders gives the assertion. In particular the hypothesis descends to subfields over which $P$ is Galois. These arguments use only meromorphic continuation of the Artin functions.

\subsection{The norm comparison}\label{subsec:7.2}

Let $\rho$ be a finite irreducible and $\Pi$ a unitary cusp of its degree. We often know equality of specified positive powers of the good spectra. Then the Satake roots have modulus one. For the equal-degree quotient
\begin{equation}
\label{eq:7-3}
\frac{L^S(s,\Pi\times\Pi^\vee)}{L^S(s,\operatorname{End}\rho)}
\end{equation}
the log coefficients before division by $k$ are
$|\operatorname{tr}T_v^k|^2-|\operatorname{tr}\rho(g_v^k)|^2$.
If they are nonnegative and the projective field satisfies $\mathrm{RZ}$, they vanish by Lemma 7.1. In fact the only possible real pole of the numerator above $1/2$ is canceled by the simple pole at one below, and the denominator is regular nonzero on the open interval by the cyclic argument. Good logarithms converge as required by boundedness of the roots. With no real assumption one may still take the limit from the right at one when both orders agree, obtaining summability of first-power discrepancies bounded away from zero.

\setcounter{theorem}{1}
\begin{proposition}\label{prop:7.2}
Let $P/F$ be the projective field of a degree $n$ irreducible with group $A\rtimes C$, where $A$ is abelian of order $n^2$. Suppose every nonidentity element of $C$ acts freely away from zero in $A$ and has order $2,3,4$ or $6$. Then $\mathrm{RZ}(P)$ gives a cuspidal match.
\end{proposition}

\begin{proof}
We have $|C|\mid n^2-1$ and $C$ is solvable by the two-prime theorem. Along a prime cyclic series of $C$ all restrictions stay irreducible by coprime degree and Clifford theory. In particular the restriction to the linear preimage of $A$ is irreducible. A lift of any element of the radical of the commutator pairing centralizes this preimage, hence is scalar by Schur's lemma and represents the identity in $A$. Thus the pairing is perfect and the matrix lines give a basis as in \S5.1. Here the pairing on the abelian group $A$ need not have prime exponent. The preimage is nilpotent and its irreducibles are matched by cyclic induction. Indeed a nonscalar element central modulo the center in a faithful nilpotent image has its eigenspaces permuted transitively. The stabilizer is subnormal. Repeat to obtain a character and induce back through prime cyclic steps. Distinct conjugates at each step follow from irreducibility and Chebotarev.

Descend across a step of prime index $\ell$ in the series, choosing the unique determinant-correct twist by coprimality. At any good power where equality remains to be checked, let $d$ be the order of its complement component. Then $\ell\mid d$. The element is conjugate projectively to that component since $1-c$ is invertible on $A$. Its squared trace norm is one by permutation of the matrix lines, of which only the identity is fixed. Candidate and target have the same $\ell$th powers. Rescale both by a common root of unity into $\mu_d$. For their traces $\alpha,\beta$ the congruence $\alpha^\ell\equiv\beta^\ell$ holds at any prime above $\ell$. Since $\beta\bar\beta=1$, $\beta$ is a unit and $\alpha\ne0$. The real subfield of $\mathbb Q(\mu_d)$ is rational, so $|\alpha|^2$ is a positive integer. Use (7.3) for all powers.

For an inert generator of its cyclic subgroup, every power of index $1,\ldots,d-1$ now has unit trace norm on both sides. Parseval for either root multiplicity list gives $d\sum m_j^2=n^2+d-1$. Writing $n=ud+r$, $0<r<d$, the minimum of $d\sum m_j^2-n^2$ is $r(d-r)$, attained only by entries $u,u+1$. Thus $r=1$ or $d-1$, with one extra or missing root. The determinant specifies that root. This proves equality and completes the descent.
\end{proof}

The endomorphism character in this proof is the permutation character on $A$, by the same trace test including translations. With $1=C_0\triangleleft C_1\triangleleft\cdots\triangleleft C_t=C$ the chosen series, it suffices for nontrivial $C$ to assume $\mathrm{RZ}(P^{C_1})$. The denominators at the successive stages are $\zeta_{P^{C_i}}$ with the same omissions, and nonvanishing propagates down the cyclic steps. In particular one may allow a central zero in the cubic-complement setting of \cite{HJ}.

\subsection{Nilpotent quotients}\label{subsec:7.3}

\setcounter{theorem}{2}
\begin{proposition}\label{prop:7.3}
Let $L/F$ have group $G$ with normal subgroup $N$ of class at most two. Suppose $C=G/N$ is nilpotent of order prime to $|N/Z(N)|$, and the effective orders on $N/Z(N)$ lie in $\{1,2,3,4,6\}$. Under $\mathrm{RZ}(L)$ every irreducible has a cuspidal match.
\end{proposition}

\begin{proof}
Induct on $|G|$. The conditions pass to subgroups by intersection with $N$, since the new quotient by the center is a subquotient of the old one. Induction from a proper subnormal subgroup is handled by cyclic automorphic induction as in Proposition 7.2. For reducible restriction to $N$, an orbit of several isotypic summands gives such a subgroup as the stabilizer contains $N$. A single type with multiplicity greater than one gives a projective irreducible of $C$ on the multiplicity space. Its finite central lift is nilpotent, hence imprimitive. Its system of imprimitivity gives the required subnormal induction as well.

We can thus suppose restriction to $N$ irreducible. Its projective image $A$ is abelian of order $n^2$ by the scalar pairing, with $n$ prime to $|C|$. For each maximal subgroup of $C$ use induction over its fixed field, then cyclic descent with prescribed determinant. For two such subgroups the changes agree over the intersection by their good factors. They are cuspidal since the restriction remains irreducible. Comparing first on one subgroup and then downstairs, any difference is a character of a prime step and its $n$th power is trivial. Thus one descent works on all maximal subgroups. For noncyclic $C$ this suffices, as all maximal subgroups are normal of prime index and every element belongs to one.

For cyclic $C$ a nonzero fixed class in $A$ has a lift whose matrix is multiplied by scalars under conjugation. Those scalars are a character nontrivial on $N$ by the pairing. Its eigenspaces give induction through a proper subgroup with cyclic quotient. Otherwise let $d$ be the effective order of a generator. If $A=1$ we have a line. For nontrivial $A$ the projective order of a lift of the generator equals $d$. Its $d$th power centralizes $A$ projectively, so lies in $A$ by the commutator character argument. It is fixed, hence trivial. Enlarge the kernel for the comparisons to include this power. The maximal subgroups over it are among those already matched.

Only powers projecting to generators remain. They have unit target trace norm by the fixed-line calculation. For each prime $\ell\mid d$ the $\ell$th powers agree. The cyclotomic congruence and (7.3) give equality of trace norms, without using freeness of proper powers. At two the sign counts and determinant decide. At three use Parseval as above. At four use the parity and determinant argument of Lemma 6.1 for Gaussian units, valid in any size. At six the trace difference in the Eisenstein integers is divisible by primes above two and three. A nonzero difference would have norm at least six, whereas two units have squared distance at most four. Thus traces agree at every power.
\end{proof}

For a class-two normal subgroup with quotient a $2$-group of exponent dividing four or a $3$-group of exponent dividing three, no extra coprimality is necessary. Retain only the Sylows of the normal subgroup away from the quotient prime. The enlarged quotient is primary and the effective action factors through the old quotient.

\subsection{Two nilpotent layers and the mixed order twelve}\label{subsec:7.4}

Suppose $B\in\mathcal O$, $A$ is abelian normal and $B/A$ nilpotent by nilpotent. Under $\mathrm{RZ}(L)$ all nontrivial irreducibles of $B$ have entire functions. If the upper layer is primary, all primitive blocks are matched. The latter conclusion also holds if $B/A$ has no section
\begin{equation}
\label{eq:7-4}
(\mathbb F_2^4\times\mathbb F_3^4)\rtimes C_{12}
\end{equation}
where a generator fixes only zero on each part and acts with respective orders three and four. In particular either sectional rank at most three suffices. If $B/A$ is a $2$-group by a cyclic $3$-group, primitive matching holds without $\mathrm{RZ}$.

Indeed in \S5.1 the projective group is a section of $B/A$ and $H$ is nilpotent, giving multiplicity one. The same-characteristic Sylow acts trivially on each primary space by normality and complete reducibility. The large primary parts would have only an elementary abelian two-action and therefore invariant isotropic lines. Thus only $X_2,X_3$ occur, with effective opposite-prime actions of exponents dividing three and four respectively. Split the two matrix factors genuinely on the inducing subgroup by coprimality. The kernel of conjugation on $X_p$ in the corresponding projective image is its translation group by the matrix centralizer argument. Proposition 7.3 applies to the class-two preimage in the corresponding linear image. The fields lie in $L$. The two different ranks give entireness by Rankin--Selberg. With primary upper layer at most one space occurs. For cyclic three action at most one binary plane occurs by \S5.3, and Langlands--Tunnell suffices.

We prove the mixed assertion by induction for a representation irreducible on a normal subgroup $N$ with projective image $X_2\times X_3$ and nilpotent quotient acting as above. Require that for every effective element of order twelve the moved space on at least one primary part have dimension at most two. This follows from the exclusion (7.4). In fact, under the injection $\Gamma\hookrightarrow\Gamma_2\times\Gamma_3$ (where $H_2$ has exponent dividing three and $H_3$ has exponent dividing four), the cube and fourth power of a lift lie separately in $X_2^h$ and $X_3^h$ as fixed translations by the centralizer calculation. Adjust separately by fixed translations in $X_2^h$ and $X_3^h$ to kill those powers projectively, since three and four are invertible on the respective spaces. This gives an order-twelve lift. In the moved spaces take two rotating binary planes, and one ternary order-four plane with either another such plane or two sign lines. The latter choice is possible by even dimension of the minus eigenspace of a symplectic operator. This produces (7.4).

Replace $N$ by the kernel of the effective action, which leaves its projective image unchanged. If a nonzero translation $v$ of order $p$ is fixed by the entire action, its matrix transforms by a character of order $p$ surjective on $N$. On one eigenspace restrict to its stabilizer, the kernel of the character. The intersection with $N$ acts irreducibly there by translating any proposed proper subspace, and has projective image $v^\perp/\langle v\rangle$ by the pairing. The quotient is unchanged, and moved dimensions cannot increase on this subquotient. Use induction and cyclic induction. Single-primary cases are covered by Proposition 7.3.

Otherwise both actions are nontrivial and the effective group is the direct product of the two primary images. All restrictions above $N$ remain irreducible. Choose maximal subgroups of indices two and three and descend the match from the first. Its change to the second differs from the prescribed match by a character through the intersection. This character extends through the first quotient, so correct it. At any other maximal subgroup the two intersections allow only character discrepancies of orders dividing two and three respectively. They agree by absence of self-twists trivial over the field of $N$, hence vanish. As before this handles noncyclic quotient. In the cyclic case the order is six or twelve and both the square and cube spectra are known. Order six works as in Proposition 7.3.

At twelve rescale the spectra into $\mu_{12}$ as before. Write $m_{jk}$ for candidate minus target multiplicities at $\omega^ji^k$, $\omega=e^{2\pi i/3}$. Square and cube give
\begin{equation}
\label{eq:7-5}
m_{j,k+2}=-m_{jk},\qquad \sum_j m_{jk}=0.
\end{equation}
The target is, up to a root shift, a product of lists in $\mu_3,\mu_4$ of lengths $\sqrt{|X_2|},\sqrt{|X_3|}$. Since a generator has no fixed directions, the moved-space bound leaves an empty row or column. It is empty on both sides by the powered spectra. For a missing row the trace difference is $2(\omega^j-\omega^{j'})(m_{j0}+im_{j1})$ on the other rows. For a missing column the opposite differences vanish and the trace difference is $2i^k\sum_jm_{jk}\omega^j$ for a remaining column. The sum lies in $(1-\omega)\mathbb Z[\omega]$ and vanishes only for constant entries, hence zero entries. In either case a mismatch has distance at least $2\sqrt3$ from a trace of modulus one. Thus (7.3) forces equality.

This last inequality can fail without the empty row or column. Start with the product of multiplicities $(2,1,1)$ and $(3,2,2,2)$, of trace one. Use integer columns of differences at $k=0,1$ whose weighted sums are $-(\omega-\omega^2)$ and $-\omega(\omega-\omega^2)$, each realized by a difference of two roots. Use their negatives for the opposite columns. These are legal counts satisfying (7.5), with squared trace $25-14\sqrt3<1$. This is a local obstruction to that comparison.

\subsection{Degrees dividing thirty}\label{subsec:7.5}

Under $\mathrm{RZ}(L)$ every nontrivial irreducible of solvable image and degree dividing thirty has entire Artin function. A primitive five has a cuspidal match. The same holds for a primitive seven if the effective complement has no element of order eight.

For primitive prime degree $p\ge5$ the proof in \S2.6 gives a projective normal plane with irreducible quotient in $\mathrm{SL}_2(p)$. Its order is prime to $p$. Otherwise two unipotents with different fixed lines generate all elementary matrices by taking powers over the prime field, contradicting solvability. The plane has a complement by coprimality, and each nonidentity element acts freely with order dividing $p-1$ or $p+1$. Use Proposition 7.2 in exactly the stated cases. An imprimitive prime degree is monomial.

For squarefree degree split a minimal normal matrix factor as in \S6.3. Its degree is a prime and is coprime to the remaining degree, so one gets genuine factors and may recurse. Every subproduct is primitive. For three use the $\mathrm{RZ}$ alternative of \S6.1 and Proposition 7.2. For six use \cite{KS}. Pair five with the remaining two, three or six by Rankin--Selberg and return by ordinary induction. In particular the argument in degree thirty needs no rank-thirty transfer.

\section{Larger icosahedral classes and quantitative agreement}\label{sec:8}

\subsection{Passing through a primitive step}\label{subsec:8.1}

Keep the assigned threes of \S4 over every intermediate field, initially assuming only two binary matches at the top. For $G\in\mathcal I$ we compare the assigned spectra for every nested pair $D\subseteq E$. The conclusion is agreement after the prescribed residue-degree power away from a summable set in $E$, and away from a finite set under $\mathrm{RZ}(KL)$. For $G\in\mathcal J$ we also compare any binary cusp over $D$ whose adjoint is the assigned three to a binary cusp over $E$ with the corresponding adjoint. The same qualifications on the exceptional set apply.

A summable set remains summable on going up. Projection of such a set down is legitimate for places of relative degree one. We do not use it for arbitrary higher degrees. Two unitary cusps with unit-modulus good roots agreeing away from such a set are equal. Indeed on approaching one from the right their mutual Rankin logarithm with one factor dualized differs by a bounded amount from the self-product logarithm. Thus there must be a pole at one. In this argument the roots have modulus one because a further power is known at the top, or because the binary determinant is unitary and the ratio has finite order. The uniqueness assertion compares two automorphic objects.

Induct lexicographically on the order of the closure group of $E/D$ and the extension degree. For a proper intermediate field both tasks decrease in this order. For a primitive step let $R/D$ be its closure inside $L$ with group $N\rtimes H$ as in \S3.2. The two routes to $R^C$ for $C<H$ have smaller closure groups, factoring the route from $D$ through $R^{N\rtimes C}$. If $H$ is noncyclic, at a good $w$ of $E$ use the cyclic subgroup generated by a Frobenius over $w$ in $R/E$. There is a degree-one place over $w$ in its fixed field. Comparing the two routes proves the adjoint assertion with the required type of exceptions, since the union over subgroups is finite.

For cyclic $H$, let $H_0$ be its full subgroup on the primes $2,3,5$. Put $T_0=R^{N\rtimes H_0}$ and $U=R^{H_0}$. The step $T_0/D$ is cyclic. For translation characteristic $p=2$ the possible nontrivial $H_0$ is $C_3$, for $p=3$ it is $C_2$ or $C_4$, and for $p\ge5$ it is $C_2$. These are consequences of the cyclic section tests, since the action is faithful irreducible for $H$ and $p\nmid |H|$. Thus $N\rtimes H_0$ belongs to $\mathcal O$ even if its module has become reducible. Theorem A supplies exact change to $U$ from $T_0$. It gives the assigned cusp by uniqueness upstairs. Change from $E$ to $U$ is cyclic and exact as well. The common residue-degree power to $U$ has exponent prime to $30$. Invert it modulo $30$ using the list of \S4.3 on the two lower fields. Only finite exceptions from $U$ entered here. This proves the nested ordinary comparison. Initial ordinary matches at $F$ identify the actual classes. Formula (4.1) and the normalized fourth power then give the remaining types.

For $\mathcal J$, the possible $H_0$ leave strong binary change to $U$ as well, by $\mathcal B$. Descend along the odd cyclic $U/E$ with the determinant prescribed from $D$. Invariance follows from the good restriction already known on $U$, and the adjoint is the assigned one by top uniqueness. Equal adjoints and determinants at a good place leave a common sign. For a power $f$ prime to $30$, negation could preserve the powered pair only when the powered ratio is $-1$. The ratio then already equals $-1$, so negation leaves the original spectrum unchanged.

For noncyclic $H$ the inductive binary changes to all $R^C$ are compatible by the automorphic uniqueness just proved. Descend from $R^J$ for a prime quotient of $H$ as in \S3.2. Its adjoint is the assigned cusp by change to $L$. Induction therefore applies to this descent over the smaller stabilizers. Equality after change to $R^{C\cap J}$ follows by compatibility, so (3.1) and its uniqueness hold. Use a proper Sylow when possible and the determinant for odd index otherwise. A noncyclic $2$-group cannot remain, since $p$ would be odd, an involution is forbidden for $p\ge5$, and at $p=3$ exponent two forces a faithful irreducible action on a line. Compare after correction at the degree-one places as above. If the binary inputs over $F$ were matched to prescribed lifts and the exceptional sets are finite, apply Lemma 2.1 over both fields. This proves strong change and finishes Theorem B(2). For summable exceptions there is no such upgrade.

For example the faithful action $\mathbb F_2^3\rtimes C_7$ belongs to both enlarged classes and lies outside $\mathcal O$. The argument depends on the paired icosahedral hypotheses.

\subsection{Densities at an odd prime}\label{subsec:8.2}

Use relative lower Dirichlet density, the lower limit of ratios of sums of $(\mathrm Nv)^{-\sigma}$ as $\sigma\downarrow1$ on the indicated sets. Suppose $H=\operatorname{Gal}(L/E)$ is a nontrivial $q$-group for an odd prime $q$. Each prescribed binary match on $L$ descends with its determinant to $E$. Uniqueness follows back down a prime cyclic series since squaring is invertible at each step and the top stays cuspidal. As in \S4.1 uniqueness gives invariance for the next step and hence existence. The adjoints are the assigned cusps. This construction uses only the hypotheses over $L$.

At the good powers satisfying the list of \S4.3, the five irreducible characters of $A_5$ on the assigned class are represented by $1,A_1,A_2$, the aligned four and $B$. The four is cuspidal by its irreducible top, as are the other nonconstant entries. Discard the summable exceptional set. On each Frobenius class of $H$ the assigned frequencies are
\begin{equation}
\label{eq:8-1}
(1,15,20,12,12)/60.
\end{equation}
Indeed every irreducible of $H$ has a match by nilpotence. Pair it with each nonconstant cusp using Rankin--Selberg. A contragredient coincidence is impossible since the former splits into lines on $L$ and the latter stays cuspidal of rank greater than one. The logarithm at one is bounded and the higher powers are summable by boundedness of the roots. Expand the class indicator on $H$, obtaining mean zero for every nonconstant assigned character. Invert the character table to give (8.1). The actual frequencies separately equal (8.1) by Chebotarev and disjointness. The two assignments need not be independent.

For a class of order $f$ the $f$th powers agree. Only the identity and the classes of prime order dividing $f$ can be confused, since powering is invertible on each remaining order. If their combined size is $m$ and their largest size $b$, the relative upper error is at most $\min(m,2(m-b))/60$. Indeed the largest class can send out no more than the capacity of the others. When the projective assignments agree, a binary sign preserving the odd-powered pair forces the powered ratio to be $-1$ and the original ratio to have order two. Thus the bounds hold simultaneously for both linear spectra. We obtain

\begin{center}
\small
\begin{tabular}{@{}lrr@{}}
\toprule
Prime & Among nonsplit primes & Overall for $C_q$ \\
\midrule
$3$ & $29/30$ & $44/45$ \\
$5$ & $7/12$ & $2/3$ \\
$q\ge7$ & $1$ & $1$ \\
\bottomrule
\end{tabular}
\end{center}

For $C_{25}$ the overall bound is $1-(24/25)(25/60)=3/5$. For $q\ge7$ powering excludes every error away from a summable set. This proves Theorem B(3). The projective count works also at two on the same matching input for $H$, giving $29/30$ among nonsplit primes for $2$-groups.

\subsection{Outer actions and the choice of sign}\label{subsec:8.3}

Let now $K/F$ be $S_5$-Galois over a totally real field with double-transposition conjugations. Let $Q$ be the sign field and $D=EQ$ for $F\subseteq E\subseteq L$. If $G\in\mathcal O$, all ordinary irreducibles of $KE/E$ have matches assuming $\mathrm{RZ}(KE)$ when $D\ne E$. For $G\in\mathcal I$ it suffices to assume $\mathrm{RZ}(KL)$. In both cases apply the $A_5$ result over $Q$ with the solvable field $LQ$, since $K\cap L\subseteq Q$ and $Q$ is totally real. This settles $D=E$. Otherwise let $c$ generate $\operatorname{Gal}(D/E)$ and let $\epsilon$ be its sign. The two threes are exchanged and quadratic induction gives the six $Y$.

Write $V$ for the standard four and $W=\operatorname{Sym}^2 V-1-V$ for the five. The summands removed are given by the invariant form and coordinatewise multiplication projected to $V$. Its trace is $r(h)=(V(h)^2+V(h^2))/2-1-V(h)$ with character notation. It has determinant one and restricts to the ordinary five. Descend the five with determinant one. Its dual is the same descent. At a good power with image $h$ the trace $a$ agrees with $r$ on even elements. At an odd element, inversion symmetry, determinant and square spectrum give the following lists.

\begin{center}
\small
\begin{tabular}{@{}llrl@{}}
\toprule
Cycle type & $a$ & $r$ & $a(a-1)-r(r-1)$ \\
\midrule
$2$ & $5,1,-3$ & $1$ & $20,0,12$ \\
$4$ & $3,-1$ & $-1$ & $4,0$ \\
$2,3$ & $3,1,-1$ & $1$ & $6,0,2$ \\
\bottomrule
\end{tabular}
\end{center}

Here and below $\omega=e^{2\pi i/3}$. The square lists are respectively five ones, three ones and two minus ones, and $1,\omega,\omega,\omega^2,\omega^2$. In the last row the two inverse pairs each sum to a sign. For the descent $\Pi$ apply Lemma 7.1 to
\[
\frac{L(\Pi\times\Pi)L(\Pi\otimes\epsilon)}
      {L(W\otimes W)L(W\otimes\epsilon)}.
\]
The degrees are $30$ and the poles at one simple on both sides. The real hypothesis handles the denominator by \S7.1. The good roots are unitary by squaring and the table gives the nonnegative log discrepancy at every odd power. This proves the five and its twist.

The four requires an orientation compatible with two different odd classes. Take a binary cusp $\alpha$ over $D$ whose adjoint is the first three, and use $\alpha^c$ for the other. Write $\delta=\det\alpha$, $X=\operatorname{Sym}^3\alpha\otimes\delta^{-1}$. By \S4.2 there is a unique $\lambda$ with $X=X^c\otimes\lambda$. Thus $\lambda^c=\lambda^{-1}$ and $\delta=\delta^c\lambda^2$. Choose a descent $d_0$ of $d=\delta/\lambda$ to $E$. Consider
\[
T_4=\operatorname{As}^+(\alpha)\otimes d_0^{-1},\qquad
 \mathcal A=\operatorname{As}^+(X)\otimes d_0^{-1}.
\]
Here the first is a cusp by \cite{As} and \cite[Theorem B(a)]{PR} since the adjoints are distinct cusps. The second denotes the degree-sixteen Asai function. Use the positive convention with pure exchange. Choose $\nu$ on $D$ restricting to $d_0^{-1}$ on the diagonal, so $\nu\nu^c=d^{-1}$. Then $(X\otimes\nu)^c=(X\otimes\nu)^\vee$. By \cite[Theorem 4.3]{GS} we may choose between $d_0,d_0\epsilon$ so that $\mathcal A$ twisted by $\epsilon$ is holomorphic at one. Both choices are holomorphic in the open strip.

Put $\Omega=1\oplus V\oplus W\oplus Y$. On even powers \S4.2 identifies $T_4$ with $V$, and the trace of $\mathcal A$ is $V(h)(a_1-1)(a_2-1)$, namely $16,0,1,1$ at orders $1,2,3,5$. These agree with $\Omega$. On odd powers let $b,a$ be the binary and adjoint traces at $h^2$. The tensor swap gives $t=\operatorname{tr}T_4=b/d_0(h)$ and $\operatorname{tr}\mathcal A=(a-1)t$. Where $(a-1)b\ne0$, the equality of parameters of $X$ and $X^c$ at the fixed place forces $\lambda(h^2)=1$. Hence $t^2=a+1$. At a four-cycle $b=0$ already.

\begin{center}
\small
\begin{tabular}{@{}lrrrrr@{}}
\toprule
Cycle type & $a$ & $V(h)$ & $t$ & $\Omega(h)$ & $\operatorname{tr}\mathcal A$ \\
\midrule
$2$ & $3$ & $2$ & $\pm2$ & $4$ & $2t$ \\
$4$ & $-1$ & $0$ & $0$ & $0$ & $0$ \\
$2,3$ & $0$ & $-1$ & $\pm1$ & $1$ & $-t$ \\
\bottomrule
\end{tabular}
\end{center}

Thus the signed Asai function divided by $L(\Omega\otimes\epsilon)$ has nonnegative log costs $8$ or $2$ at the respective errors, zero otherwise. The two degrees are sixteen. The numerator is regular at one by choice and the denominator has no invariant, since the sign is absent from $\Omega$. The real hypothesis and the unitary good roots, which follow by squaring at inert places, give all remaining hypotheses of Lemma 7.1. This identifies the four, and twisting gives the other four. The sign is classical. This completes the list.

\subsection{A normal product}\label{subsec:8.4}

Suppose a Galois group $\mathcal G$ has normal subgroup $A=A_5^\Omega$ and solvable quotient $B$, with fixed field $M$ of $A$. Assume the base totally real and each complex conjugation fixes each position and acts there as a nonidentity inner involution. Suppose $B\in\mathcal O$, imposing $\mathrm{RZ}$ on the total field if an outer action occurs in a position stabilizer. Alternatively take $B\in\mathcal I$ with that real premise throughout.

Take a type $\tau$ of $A$ in an irreducible, and write $B_\tau$ for its stabilizer. With at most one nontrivial position, holomorphy follows if the multiplicity representation of $B_\tau$ is induced from a matched primitive block. With two positions require it to be induced from a line. In both cases exclude only the trivial representation itself.

Indeed for a position stabilizer conjugation gives an actual map to $S_5$. The fixed field of the preimage of the position stabilizer and the fixed field of the kernel of its sign are both totally real since the assumption holds for all conjugates of complex conjugation, and both lie inside $M$. At any subgroup between $A$ and this stabilizer one can therefore use the preceding theorems over its actual fixed field, with solvable group a subgroup of $B$ over the position field. On a three the type stabilizer cannot use an outer automorphism fixing that position. On a four or five use either extension to $S_5$. Pull these genuine representations back, tensor-induce one for each orbit of the type stabilizer and take their product. This extends $\tau$ to the preimage of $B_\tau$ even for a nonsplit group.

Taking the space of $A$-intertwiners gives the multiplicity representation. If induced from $\sigma$ on $J\le B_\tau$, the original function is the function over $M^J$ of the type extension restricted to the preimage of $J$ tensored with $\sigma$. With one slot use Rankin--Selberg over precisely this field. With two labelled slots apply it to the two cusps absorbing the line, using the transported conjugate second factor for a formerly exchanged pair. With two exchanged slots use \S5.2 over the quadratic stabilizer field. The conclusion follows by \S2.3. This proves in particular the single-normal-$A_5$ assertion in every primitive matching range above, with the specified inputs for $B$. It gives no general product of three nonlinear factors.

\subsection{A fixed-frequency zero count}\label{subsec:8.5}

We will use the following standard form of the Landau calculation. Let $U$ be a quotient of two completed standard functions of unitary cusps of ranks greater than one, or of nontrivial finite-order Hecke characters with no norm-power factor. One may take products as well. Suppose the coefficient at the integer $N>1$ in the negative logarithmic derivative of the finite part is $b_N$. For the signed orders, positive at zeros,
\begin{equation}
\label{eq:8-2}
\sum_{\substack{0<\Re\beta<1\\|\Im\beta|\le T}}
      \operatorname{ord}_\beta(U)N^\beta
       =-\frac{T}{\pi}b_N+O_N(\log^2(3+T)).
\end{equation}
The implied constant also depends on the fixed functions. We recall the details since (8.2) will count multiplicities.

The completed factors are entire of order one, with no boundary zeros, and their divisors are symmetric under $\beta\mapsto1-\bar\beta$. For the standard analytic properties see \cite[\S3]{BTZ}. Real parts of their Hadamard logarithmic derivatives on a fixed far right line give $O(\log(3+|t|))$ zeros per unit height window, by positivity of the zero terms and Stirling. Integrate $-(U'/U)(s)N^s$ up this line and back on its reflection, dividing by $2\pi i$. Choose the two ordinates separately within one of $\pm T$, at distance $\gg1/\log(3+T)$ from all zero ordinates. Subtract the expansion on the right edge from that on each horizontal segment. Nearby zeros cost $O(\log^2(3+T))$ and distant ones have a summable squared-distance tail. On the right the isolated frequency gives $Tb_N/\pi+O_N(1)$ and all others contribute $O_N(1)$ by absolute convergence. Reflection on the left gives frequencies $\log(Nm)$ with $m\ge1$, none zero. Gamma and conductor terms cost $O_N(\log(3+T))$ by Stirling and integration by parts on the right. Residues are negative signed orders times $N^\beta$. Restoring the endpoints costs $O_N(\log(3+T))$, proving the formula.

\subsection{What a cubic icosahedral error would cost}\label{subsec:8.6}

Let $M/E$ be cyclic cubic with character $\epsilon$ and suppose the two binary matches are supplied over $M$ for an $A_5$ field $K/E$. Use determinant-correct descents. Normalize the finite lifts to have the same scalar on the common binary cover by using the scalar of the first lift on the second model. This is multiplicative because the central signs agree, and differs from the original choice by a character that can be untwisted. Write $\delta$ for their common determinant. The two normalized cubes coincide on $M$, hence on $E$ by the cubic fibre theorem and equality of determinants in degree four. The normalized fourth powers likewise agree.

Under $\mathrm{RZ}(KM)$ \S4.3 leaves only a simultaneous identity/order-three interchange. In either binary slot the alternatives at such a power are $(c,c)$ and $(c\omega,c\omega^2)$, where $c$ is the common cube scalar divided by the determinant. Without this premise let $u_i$ be the sum of the binary ratio and its inverse for the two candidates. Their cubic transforms $u_i^3-3u_i$ are prescribed and $u_1^2+u_1-1=u_2^2+u_2-1$. At order five the transforms are distinct. Thus $u_1+u_2=-1$ and summing the transforms gives $2+3u_1u_2=-1$, recovering both values individually. At orders one and three both must choose the same one of $2,-1$. At order two the alternatives are $-2,1$. The mixed choice would make only one normalized cube trace zero, impossible since it equals $u_i$ times the binary trace. Thus the only additional error has both $u_i=1$ at true order two.

For the first test take $V,W$ the first ordinary three and the ordinary five, $A,C$ their adjoint and normalized fourth-power candidates, and assume $\mathrm{RZ}(KM)$. For the second take $V=r_1$, $W=r_1\otimes\operatorname{Ad}r_2$, $A=\Pi_1$ and $C=\Pi_1\boxtimes\operatorname{Ad}\Pi_2$ by \cite{KS}. This test has no real premise. Both candidates $C$ are cuspidal, since their changes to $M$ match irreducibles. In both tests every good power satisfies
\begin{equation}
\label{eq:8-3}
\operatorname{tr} C-\operatorname{tr} W=2(\operatorname{tr} A-\operatorname{tr} V).
\end{equation}
Indeed the ordinary changes of traces are $\pm6,\pm3$ and the binary ones are $\pm6c,\pm3c$. At the additional error both true traces in the binary test vanish and the candidate adjoint in the second slot has trace two. A nonmatching binary place has nonzero discrepancy in the corresponding test.

Each $W$ is induced from one character. For the five use a nontrivial cubic character on $A_4$, of multiplicity $(5+3+4)/12=1$. For the six use $\operatorname{Sym}^5r_1\otimes\delta^{-2}$, an identity checked on the binary cover by the trace $x^5-4x^3+3x$. At odd lifts of order five the binary traces $x,y$ satisfy $xy=-1$ and $y^2-1=-y$, so the trace of the six is one. At orders two and three projectively it vanishes. Its squared norm is $(36+24)/60=1$. The preimage of the dihedral normalizer of a five-cycle preserves the two extreme weight lines together, the span fixed by the order-five lifts. These lifts occur by taking the derived group of the binary image, which surjects on $A_5$ and equals the double cover since there is no ordinary binary embedding. An inverting element exchanges the two lines. Its eigenlines in this plane are stable under the normalizer preimage, generated by the scalars, the lifts and that element. Induce either eigenline and use the index six. No automorphic symmetric fifth is used.

For a quadratic or trivial character $\chi$ of $E$, set $\theta_j=\chi\epsilon^j$ and $F_j=L_E(W\otimes\theta_j)$ for $0\le j<3$. On good products the ratios $U_j=L^S(C\otimes\theta_j)/L^S(W\otimes\theta_j)$ are squares by (8.3), and their product is one by restriction to $M$. At $1/2\le\Re\beta<1$ their orders equal those of the corresponding completed ratios by the local standard bounds. These orders sum to zero, are even and are at least $-\operatorname{ord}_\beta F_j$. Thus
\[
\sum_j|\operatorname{ord}_\beta U_j|
      \le4\sum_j\left\lfloor\operatorname{ord}_\beta F_j/2\right\rfloor .
\]
Given an error choose the least residue degree of a mismatching place over its rational prime $p$. In the coefficient at that norm all smaller degrees agree at every power. Weak approximation of square classes gives independent unramified signs above $p$. At least one choice leaves a nonzero coefficient in the finite logarithmic derivative for $j=0$. Apply (8.2) to the completed quotient, reflect and use the last inequality. We obtain for some such $\chi$
\begin{equation}
\label{eq:8-4}
\sum_{j=0}^2\sum_{\substack{1/2\le\Re\beta<1\\|\Im\beta|\le T}}
   \left\lfloor\operatorname{ord}_\beta F_j/2\right\rfloor\gg T.
\end{equation}
This holds separately for the quintic and sextic fields on the stated hypotheses. In the affine $\mathbb F_2^6\rtimes C_9$ case (with the faithful action of \S11) over $\mathbb Q$ with $E$ the point field and $M$ fixed by $C_3$, one may take $\chi=1$. A mismatching prime must project to a generator in the cubic quotient. Its affine action has one fixed point and all other cycles of length nine, since even the cube fixes only zero on the translation space. Only that degree-one place can mismatch. The matching over $M$ from original binary data follows through the cyclic cubic followed by a group in $\mathcal B$. No upper estimate excluding (8.4) is assumed.

\section{What separate moments can detect}\label{sec:9}

\subsection{A cubic test in rank two}\label{subsec:9.1}

\begin{figure}[!tbp]
\centering
\includegraphics[width=\textwidth]{figures/fig2_density_and_moments_102_1B.pdf}
\caption{\textbf{Nonsplit/inert descent agreement densities (without real-zero hypotheses) and the cubic-fibre moment barrier.}
\textbf{(a)}~Lower relative Dirichlet densities among nonsplit or inert primes proved without any real-zero hypothesis across icosahedral $A_5$ descent (Theorem~B(3), green), $\mathrm{PSL}_2(7)$ rank-$3$ descent (\S\ref{subsec:9.5}, navy hatched, assuming an $M$-match and unitary isobaric weak adjoint), general $\mathrm{GL}_2$ cubic descent (Proposition~\ref{prop:9.1} and \S\ref{subsec:9.2}, teal dotted; the two-Haar entry $0.217 < \sqrt{3}/\pi - 1/3$ is the abstract coupling optimum and the one-Haar entry assumes temperedness and one $\mathrm{SU}_2$ Haar law), and tempered $\mathrm{GL}_3$ quadratic descent (\S\ref{subsec:9.4}, amber cross-hatched, assuming cuspidal weak adjoints).
\textbf{(b)}~The quartic moment polynomial $P(x) = -x(x-5)^2{(x+4)}$ (\S\ref{subsec:9.1}): along every distinct cubic-fibre mismatch, $P(x) + P(y) = s(s-1)^2(s-10) \le 0$ on $s = x + y \in [0, 4]$ (crimson dashed), whereas the exact agreement diagonal $2P(x)$ peaks at $+216$ at $x = -1$ (green solid), forcing $\langle P(x) + P(y)\rangle = 36D + O(1)$ and hence lower inert agreement density at least $36/216 = 1/6$.}
\label{fig:densities}
\end{figure}

Use $G=N\rtimes H$, $E=L^H$, $M=L^J$ as in \S3.3, now with $[H:J]=3$ and $\eta$ a nontrivial character of the quotient. Suppose strong change of the binary cusp $\pi$ to $M$ is available and $\pi$, its adjoint and its normalized symmetric fourth remain cuspidal over $L$. Use the unique determinant-correct descent $\Pi$ to $E$. Suppose every element with $\eta(g)\ne1$ has one fixed point on $G/H$, or $N$ is abelian and the three changes with prescribed good parameters to every $F_\lambda$ in (3.4) are available. In the latter case the changes are automatic for nilpotent $H$ by subnormality.

\setcounter{theorem}{0}
\begin{proposition}\label{prop:9.1}
The restricted binary spectrum and that of $\Pi$ agree on a set of lower relative Dirichlet density at least $1/6$ among inert primes and at least $4/9$ overall.
\end{proposition}

For good $w$ of $E$ and $k\ge1$ use weight $(\mathrm Nw)^{-k\sigma}/k$ on powers with $\eta_E(w)^k\ne1$, $\sigma>1$. Denote the sum by brackets and its total mass by $D$. Let $x,y$ be adjoint traces on the two sides at these powers. Each is the squared absolute value of the binary trace minus one, real and at least $-1$, including for non-tempered data. We have
\begin{equation}
\label{eq:9-1}
D=\tfrac23\log\frac1{\sigma-1}+O(1),\qquad
 (\langle x\rangle,\langle x^2\rangle,\langle x^3\rangle,\langle x^4\rangle)
           =(0,1,1,3)D+O(1),
\end{equation}
and likewise for $y$. Indeed the cycle calculation of \S3.3 transfers the first calculation to $F$ with weight $(2-\eta-\eta^2)/3$ or to the fields of (3.4) with their extra character weights. For the second use $E$ directly. If $a,b$ are adjoint and fourth-power traces, $a^2=1+a+b$. The standard logarithms and the unequal-rank product for $ab$ are bounded at one. The two self-products give mean one after normalization by $D$, with only the trivial weight contributing a pole because the top cusps cannot split. Expand $a^3=a+a^2+ab$ and $a^4=(1+a+b)^2$. Absolute convergence of the power sums for the squares on $\sigma>1$ follows from positivity and Landau applied to the self-products, and the mixed sums follow by Cauchy--Schwarz. This justifies using all powers before taking the limit.

The ratio sums $x-1,y-1$ have the same cubic transform $u^3-3u$. If $x\ne y$ this gives $xy=s^2-3s$ for $s=x+y$ and $0\le s\le4$ by the discriminant. For $P(x)=-x(x-5)^2(x+4)$, expansion gives
\[
P(x)+P(y)=s(s-1)^2(s-10)\le0 .
\]
When $x=y$, the only distinct binary pair with equal determinant and cubes could be a simultaneous negation. The ratio must cube to $-1$, and ratio $-1$ leaves the pair unchanged. Thus an actual mismatch here has $x=y=2$ and negative sum. In every case the sum is at most $216$ times the indicator of exact agreement, since $P$ has maximum $108$ on $[-1,\infty)$. By (9.1) its summed value is $36D+O(1)$. Higher powers have bounded \textbf{indicator} mass, giving $1/6$ among inert primes. Add the split third. $\square$

\subsection{Sharpness for abstract marginals}\label{subsec:9.2}

The infimum for these four marginal moments alone is $1/6$, even for tempered spectra. Take determinant one and trace $t$, so $x=t^2-1$. Give mass $1/6$ to agreement at zero, $1/3$ to the pair $0,\sqrt3$ in random order, and $1/2$ to the two distinct roots near one of $t^3-3t=-2+\delta$ in random order. Negate both simultaneously with probability $1/2$. Both adjoint laws approach masses $1/3,1/2,1/6$ at $-1,0,2$, with the required moments. Keep $1-\varepsilon$ of the model and use identical pairs for the remaining mass. For fixed $\varepsilon>0$ the correcting moment vector tends to the desired one as $\delta\downarrow0$. The latter is interior to the four-moment body on $[-1,3]$. Indeed the law of $1+2\cos\theta$ with density $(1-\cos\theta)d\theta/\pi$ on $[0,\pi]$ has those moments and full support. A supporting hyperplane would give a nonzero nonnegative polynomial of integral zero. Thus exact correction is possible with agreement $1/6+5\varepsilon/6$.

For the full $\mathrm{SU}_2$ law take eigenangles $\pm\alpha$, with $\alpha$ on the circle of density $(1-\cos2\alpha)/(2\pi)$. Conditional on $\ell\alpha$ modulo $2\pi$ for odd prime $\ell$, the $\ell$ points have probabilities $(1-\cos2\alpha_j)/\ell$. Partition a unit circle by these probabilities and use a uniform point and its translate by $1/2$ to select the two indices. For $\ell\ge5$ every interval has length less than $1/2$, so agreement probability is zero, since opposite angles share a fibre only on a null set.

At three write $\phi\in(0,\pi/3)$ for the smallest adjoint angle in a cubing fibre. The three values are
\[
a=1-\cos\phi-\sqrt3\sin\phi,\quad b=1-\cos\phi+\sqrt3\sin\phi,\quad
 c=1+2\cos\phi.
\]
The density of $\phi$ is $3/\pi$ and the conditional probabilities are $p_j=(3-j)/6$ for $j=a,b,c$. Only $p_a$ exceeds one half. The unavoidable matching mass $2p_a-1$ is attained by the same translation construction. The optimum for two Haar laws is therefore $\sqrt3/\pi-1/3$, by integrating $-a/3$.

Even one true Haar law gives a strict improvement if both sides are tempered. Put
\[
P_0(X)=(-20X+21X^2-2X^4)/9,\qquad
 f(s)=(4-s)(2(s-1)^2+3)/9.
\]
For distinct $i<j$ on this fibre, $D_{ij}=P_0(i)-P_0(j)=(j-i)f(i+j)$ with $j-i=\sqrt{3s(4-s)}$, $s=i+j$. At $a$ a nonmatch loses at least $D_{ab}$ from the true side, whereas the gains at $b,c$ are at most $D_{ab}$ and $D_{ab}+D_{bc}$. Equality of the means of $P_0$ by (9.1) gives
\[
\max D_{ab}\ \Pr(\text{agreement})\ \ge\
       \frac3\pi\int_0^{\pi/3}((-a/3)D_{ab}-p_c D_{bc})\,d\phi .
\]
Differentiation on $0\le a+b\le1$ gives the maximum $49\sqrt{21}/72$ at $a+b=1/2$. For the integral substitute $q=2\cos\phi$ and $q=2\cos(\pi/3-\phi)$ respectively. It becomes $\sqrt3(2I-J)/(4\pi)$, where
\[
\begin{aligned}
 I&=\int_1^2(\sqrt{3(4-q^2)}-2+q) f(2-q)\,dq
         =20\pi\sqrt3/27-82/45,\\
 J&=\int_1^2(4-q-\sqrt{3(4-q^2)}) f(2+q)\,dq
         =188/45-20\pi\sqrt3/27 .
 \end{aligned}
\]
Here $9f(2\mp q)=10\mp3q\pm2q^3$. This gives the lower bound $(5/3-88\sqrt3/(45\pi))72/(49\sqrt{21})>0.188$. To pass to prime densities take subsequential weak limits of the normalized Dirichlet measures. Temperedness permits deleting higher powers in the moments. Off the finitely many singular fibres the branches are separated, and the first marginal gives these exceptional fibres zero mass, including $x=2$. Thus the exact agreement test passes to the limit. The abstract couplings give no examples of errors between global forms.

One sufficient input for the true law in the single-fixed-point setting is good-place temperedness of the original form and cuspidality of the normalized positive even symmetric powers over $F$. For the symmetric powers in the non-CM Hilbert case with essentially square-integrable infinity components see \cite[Theorem A]{NT}. Each nonconstant even character has mean zero by the standard function and its cubic twists with the weight in \S9.1. The cycle calculation transports the means to the selected powers on $E$. Boundedness removes higher powers. The even characters span polynomials in the adjoint trace and hence determine its distribution on the compact interval. Temperedness on the candidate side also follows from the common cubes.

\subsection{Cubic determinant in rank three}\label{subsec:9.3}

Use the same single-fixed-point condition with a ternary cusp $\pi$, strong cuspidal change to $M$, and any descent $\Pi$ to $E$. Suppose both have unitary cuspidal weak adjoints on $\mathrm{GL}_8$, or each has a weak adjoint consisting of at most two distinct self-dual unitary cusps of ranks at least three without the corresponding cubic self-twist. Then \textbf{every descent has the right determinant} whenever the stated lift hypotheses hold. The adjoint is unchanged by twisting the descent through $M/E$.

For a powered parameter put $t=\operatorname{tr}A$, $d=\det A$, $T=|t|^2$, $x=T-1$ and $z=\operatorname{tr}(A^3)/d$. Use the averages in (9.1) divided by $D$. Newton's identities and unitarity give
\begin{equation}
\label{eq:9-2}
z=t^3/d-3x,\qquad
 \operatorname{tr}(\wedge^2\operatorname{Ad} A)
 =\tfrac12(x^2-|t^2-2d\bar t|^2+1)=2\Re z+3x-2.
\end{equation}
Neither ternary cusp has the indicated cubic self-twist because that would split it over $M$. For $r$ adjoint summands the means of $T,x^2,T^2$ tend respectively to $1,r,1+r$. Indeed distinct self-dual summands cannot differ by a cubic twist without a cubic self-twist. For a cuspidal eight its determinant excludes that twist.

Both nontrivial cubic twists of the exterior square of the adjoint are regular and nonzero at one. Take the square root within the cubic character group and twist before taking the exterior square. Each resulting constituent is non-self-dual, so its Rankin square has no pole and the symmetric and exterior factors have no zero by \cite[Theorem 1.1]{Sh}. Cross terms are regular and nonzero by the same twist exclusion. The untwisted incomplete exterior square has pole order $b\ge0$ by the same nonvanishing. Thus (9.2) gives mean $\Re z=1+b/2+o(1)$. Absolute convergence for $T,x^2$ follows by positivity as before, and controls $|t|^3$ and the combined exterior logarithm on $\sigma>1$.

A wrong determinant gives $z'=\xi z$ for a primitive cubic root at every selected power, by equality of cubes. Since $|1+\xi|=1$ and $\Re(1+\xi)=1/2$,
\[
\Re z+\Re z'\le |t|^3-3x/2 .
\]
Averaging and applying Cauchy--Schwarz to $|t|$ and $|t|^2$ gives $2\le\sqrt{1+r}\le\sqrt3$, impossible.

A finite Steinberg place up to twist supplies an example of the lift hypotheses. The irreducible auxiliary $\mathrm{SL}_2$ action persists on restriction and in the descent, so \cite[Theorems 1.2 and 1.3]{Ga} applies on both sides. Monomial alternatives, also after quadratic change, would have trivial auxiliary action. In the remaining $3+5$ adjoint case the three is the self-dual twist of the ternary input by the binary adjoint description and the symmetric-power identity; the five-dimensional summand cannot carry a cubic self-twist since $3\nmid 5$, while the Steinberg place on the three excludes induction from a cyclic cubic.

\subsection{Two density tests in rank three}\label{subsec:9.4}

Assume now in the quadratic or cubic version that both weak adjoints are cuspidal and remain so over $L$, and in the cubic version that they are of orthogonal type. At two use the determinant-correct descent. At three \S9.3 applies. Write $t,t'$ for the traces and $T,U$ for their squared norms, with $x=T-1,y=U-1$.

In the quadratic case a mismatch flips two signs, so $t=a+b+c,t'=a-b-c$. Here $|a|=1$, since a nonunit pair would have to receive the same sign by conjugate inversion. For $u=|b+c|^2$ we have $x+y=2u$ and
$x^2+y^2=2u^2+8\Re(a\overline{b+c})^2\le2u^2+8u$.
On tempered data $u\le4$ and at agreement $-1\le x=y\le8$. Thus $x^2+y^2-8(x+y)$ is bounded above by eighteen times the agreement indicator. The means of $x,y$ tend to zero and of $x^2,y^2$ to one. This proves at least $1/9$ inert and $5/9$ overall. In general subtract the limsup of the weighted mean of the positive excess over that pointwise bound from two before dividing by eighteen.

In the cubic case put $S=\Re(t^3/d)$ and $g(t,d)=2S-T^2$. Orthogonal type makes $b=0$ in (9.2), so the mean of $g$ is zero in the limit. It is bounded above by $2T^{3/2}-T^2\le27/16$. A projective mismatch assigns all three distinct cubic multipliers by determinant. This forces temperedness of those spectra by conjugate inversion. Order the roots so $t=a+b+c,t'=a+\omega b+\omega^2c$. With $h=a/b+b/c+c/a$ we have $T-3=2\Re h$, $U-3=2\Re(\omega^2 h)$ and $|h|^2=3+2\Re z$. Consequently
\[
T^2+TU+U^2=3(S+S'),\qquad
 g(t,d)+g(t',d)=-(T-U)^2/3 .
\]
If $T=U$ then $t^3=t'^3$ by (9.2) and equality of $z$. The determinant and trace determine the other coefficient, giving projective agreement. If a set of inert primes of relative lower density $c_0$ forces $|T-U|\ge\delta>0$ for every nonprojective alternative, the lower relative density of projective agreement is at least $8\delta^2 c_0/(81+8\delta^2)$. Indeed for matching proportion $m$ the means give $\delta^2(c_0-m-o(1))/3\le27m/8+o(1)$. Only indicator masses of higher powers were dropped.

There is a useful extension for an abelian normal $N$ with nilpotent quotient, without a splitting. Let $H$ be any subgroup and $J\triangleleft H$ of index $\ell=2,3$. The appropriate true weight is the permutation character on $G/H$ minus $1/\ell$ times that on $G/J$. It counts the fixed cosets on which the conjugate acts nontrivially modulo $J$. Each irreducible of $G$ is induced from a character of a subnormal subgroup. Indeed a weight stabilizer for $N$ contains $N$ and is subnormal. The multiplicity action over that weight is projective for a nilpotent quotient, so the central lift is monomial. Line stabilizers still contain $N$. Average the character inductions over a cyclotomic splitting field and use M\"obius inversion on primitive characters of each cyclic quotient. This expresses the weight as a rational combination of permutations from subnormal subgroups with coefficients summing to $1-1/\ell$ by the trivial multiplicity. Thus the same true means follow from unweighted means over cyclic towers when the original cusp and adjoint remain cuspidal up to $L$ and, for the cubic equality, all the adjoints used are of orthogonal type. Keep the same hypotheses on the descent and its adjoint, and the strong change to $M$. The calculation on $E$ still uses $H/J$ directly.

\subsection{The two complex threes of the group of order 168}\label{subsec:9.5}

Take a $\mathrm{PSL}_2(7)$ field $K/E$, a cyclic extension $M/E$ of degree two or three, and \textbf{assume} a match on $M$ for the restriction of a complex three $V$ and a unitary isobaric weak adjoint $A$ for the descent on $E$. In the cubic case assume that the adjoint is orthogonal. The two extensions are disjoint by simplicity. Let $\Pi$ denote the descent to $E$ and require the weak adjoint input for this cusp. The ordinary character data \cite{GN} at orders $1,2,3,4,7,7$ have class sizes $1,21,56,42,24,24$ and traces $3,-1,0,1$ and the two roots of $X^2+X+2$. The determinant is one and $W=\operatorname{Ad}V$ has norm one by this list. In fact $W$ is induced from a nontrivial cubic character of the Borel group of order 21. The nonidentity double coset intersects in the split torus and inverts the character, giving norm one by Mackey. Thus $A$ remains cuspidal over $M$ by the pole count. A finite discrete component upstairs suffices for the stated weak lifting by \cite{Ga}, since a reducible parameter downstairs would remain reducible upon restriction. The irreducible adjoint rules out a monomial or essentially self-dual alternative.

At two choose the determinant-one descent, which exists uniquely because twisting through the quadratic step changes the determinant. Let
\[
Q(t)=T^2+6T+(52-12T)\Re t=x^2+8x+7+(40-12x)\Re t.
\]
For a sign flip fixing a true root $a$, the candidate trace is $2a-t$. At orders one and two the difference $Q(2a-t)-Q(t)$ is zero, leaving only identity versus involution. At three it is $48$ for $a=1$ and $36$ otherwise. At four it is zero for $a=1$ with equality of spectra, and $16$ for $a=\pm i$. At seven the roots are $a,a^2,a^4$. For $v=a^2+a^{-2}$ we have $|2a-t|^2=4+2v$ and $Q(2a-t)-Q(t)=68+36v$. Indeed with $u=a+a^{-1}$ and $w=a^3+a^{-3}$ one uses $u+v+w=-1$, $uv=u+w$ and $v^2=2+w$. The cubic $X^3+X^2-2X-1$ for $v$ increases up to $-17/9$ from the left and there has value $-287/729$, so the difference is positive.

Let $\epsilon$ be the quadratic sign and define a product, writing $\times$ for the corresponding tensor on the finite side,
\[
\begin{aligned}
 F(B,C)={}&L(C\times C)L(C)^8[L(B)L(B^\vee)]^{20}\\
 &{}\cdot[L(C\times(B\otimes\epsilon))
           L(C\times(B^\vee\otimes\epsilon))]^6 .
 \end{aligned}
\]
For $F(\Pi,A)/F(V,W)$ the sign gives precisely these differences at inert odd powers and all other differences vanish. The degrees agree and the simple poles at one cancel. The remaining factors are units there by unequal ranks and irreducibility. Thus outside a summable set errors can occur only by the interchange. The real part of $\log(L^S(\Pi)/L^S(V))$ is bounded at one. Since the changes in trace are $\pm4$, the two error masses differ by $O(1)$. Chebotarev bounds the identity direction by an overall density $1/336$, giving at least $83/84$ inert and $167/168$ overall. Under $\mathrm{RZ}(KM)$ Lemma 7.1 excludes all other errors at every good power. Then $\operatorname{tr} A-\operatorname{tr}W=2(\operatorname{tr}\Pi-\operatorname{tr}V)$, giving (8.4) with two twists and the degree-eight Hecke functions by exactly the same coefficient and order argument.

At three the finite true side has $T=9,1,0,1,2$ and $S=27,-1,0,1,5/2$ at the five orders, giving the means in \S9.3 by Chebotarev. Thus every descent has determinant one. For the sum of the two $g$ values in \S9.4 we obtain

\begin{center}
\small
\begin{tabular}{@{}lrr@{}}
\toprule
Order & Projective agreement & Projective mismatch \\
\midrule
$1$ & $-54$ & $-27$ \\
$2$ & $-6$ & $-3$ \\
$3$ & $0$ & $-27$ \\
$4,7$ & $2$ & $\le0$ \\
\bottomrule
\end{tabular}
\end{center}

For the first three rows the nonprojective alternatives have $U=0,4,9$ respectively, by assigning the three different multipliers. At an element of order three a projective match is exact since the list is all three cube roots. Count in units of $1/168$ of the inert mass. For order-three error mass $e$ and projective agreements $m$ at orders four and seven together, the table gives $2m\ge27+63+27e+o(1)$ and $m\le90+o(1)$. Hence $e\le10/3+o(1)$ and $56-e+m\ge101+o(1)$. This gives at least $79/252$ exact and $101/168$ projective agreement on inert primes, and $205/378$ exact overall.

For the example with closure $\mathbb F_3^2\rtimes C_4$ over $F$, take $E$ the point field and $M$ fixed by the square subgroup of the complement. A match over $F$ for a $\mathrm{PSL}_2(7)$ three supplies the match over $M$ through the quadratic and two nonnormal cubics in \S3.4. Both cubic steps use unrestricted ternary transfer from \S2.5. The restrictions stay irreducible by disjointness and the isobaric changes cuspidal by the pole test. We assume the initial match and the indicated adjoint input.

\section{The noncyclic exceptional step}\label{sec:10}

\begin{figure}[!tbp]
\centering
\includegraphics[width=\textwidth]{figures/fig3_group_classes_and_obstruction_102_1B.pdf}
\caption{\textbf{Forbidden affine sections and the noncyclic degree-64 triple-zero obstruction.}
\textbf{(a)}~Exact affine section-exclusion criteria (\S\ref{subsec:2.1}) distinguishing the five hereditary solvable classes $\mathcal{C} \subset \mathcal{B} \subset \mathcal{O}$ and $\mathcal{J} \subset \mathcal{I}$ across forbidden sections $(p, d)$ and $\mathbb{F}_2^6 \rtimes T$ (red hatched: excluded; pale green: permitted).
\textbf{(b)}~Zero-multiplicity quantization in the sole noncyclic affine degree-$64$ obstruction $G = \mathbb{F}_2^6 \rtimes T$ (Theorem~D, \S\ref{sec:10}): failure of strong ternary base change forbids every non-multiple of $3$ (red hatched), forcing all zeros of $\Lambda_{D_1}(s, \pi_{D_1} \otimes \chi_{D_1})$ onto multiples of $3$ (green) alongside a linear-in-$T$ count of triple zeros over the cubic subfield $K_0$.}
\label{fig:classes-obstruction}
\end{figure}

Let $G=N\rtimes T$ be as in Theorem D, $Z=Z(T)$, $V=T/Z\simeq\mathbb F_3^2$ and $E=L^T$. Write $D_1=L^{N\rtimes Z}$ and identify $V$ with $\operatorname{Gal}(D_1/F)$. Identify $a\in V^*$ with the character $v\mapsto\omega^{a(v)}$ inflated to $G$. The group $G$ belongs to $\mathcal B$ by the Sylow exponents and the section tests, and every proper section belongs to $\mathcal C$. Assume $\pi_L$ cuspidal.

\subsection{The nonlinear function and an integral congruence}\label{subsec:10.1}

For a maximal $J<T$ descend $\pi[J]$ to $\Pi$ as in \S3.2. The proper-subgroup comparisons (3.1) hold at every place. The function $f(h)=\delta_{\langle h\rangle}(h)$ factors through $V$ since $\langle h,Z\rangle$ is proper and $f|_Z=1$. Write $f(v)=\omega^{d(v)}$. Then $d(tv)=td(v)$ on every line. Failure of change requires $d$ nonlinear by the local cover argument. This possibility is genuine at the level of subgroup restrictions. For coordinates $a,b$ with $J/Z$ given by $b=0$, take $d(a,b)=a^2b$. Its restrictions are linear on every line, but it vanishes on the axes and is nonzero on their sum.

There are local ways to rule it out. If a finite place of $E$ has full decomposition group $T$ in $L/E$ and the desired parameter $R$ remains irreducible upon restriction over $L$, Schur's lemma makes the comparison a character of $T$. The same holds if $R$ is unramified with zero monodromy and inertia maps onto $T$, or if $R$ is so unramified and has nonzero Frobenius trace there. On inertia the other parameter acts as the scalar $f$ by the comparison on each cyclic preimage. If the inertia image $I$ is proper, $T/I$ has order three. With $t$ a Frobenius image the nonzero trace gives $f(it)=f(i)f(t)$ for $i\in I$. Inversion and conjugation give the same formula on $It^2$. This proves multiplicativity.

Assume henceforth that strong change fails. Represent the four lines by
\[
v_1=(1,0),\qquad v_2=(0,1),\qquad v_3=(1,1),\qquad v_4=(1,-1).
\]
Let $m_a$ count the agreements of $a$ with $d$ on these representatives. The Fourier coefficient of $f$ at $a$ is $c_a=(m_a-1)/3$ by summing each line. In $\mathbb F_3$,
\begin{equation}
\label{eq:10-1}
3c_a=-\sum_j d(v_j)^2+2a\left(\sum_jd(v_j)v_j\right).
\end{equation}
Indeed the agreement indicator is $1-(d(v_j)-a(v_j))^2$ and $\sum_j a(v_j)^2=0$. The map $(d_j)\mapsto\sum_jd_jv_j$ has rank two and kernel the linear evaluations. Thus (10.1) is nonconstant affine in $a$. If integers $u_a,v_a'$ satisfy $3v'_a=\sum_b3c_bu_{a+b}$, reindex by $a+b$ and subtract two distinct values of the affine part modulo three. It follows that $\sum_a u_a\equiv0\pmod3$.

Let $U_a$ be the formal incomplete standard product over $E$ for the restriction of $\pi\otimes\chi\otimes a$, and $V_a'$ the actual product for $\Pi\otimes\chi_E\otimes a_E$, for a unitary character $\chi$ on $F$. At every good power the trace discrepancy is multiplication by $f$, so
\begin{equation}
\label{eq:10-2}
(V_a')^3=\prod_b U_{a+b}^{3c_b},\qquad
 U_a=\prod_{[\lambda]}L_{F_\lambda}^S
       (\pi_{F_\lambda}\otimes(\chi a)_{F_\lambda}\otimes\widetilde\lambda).
\end{equation}
The second identity in (10.2) is (3.4). All $F_\lambda$ are reached by cyclic towers since $T$ is nilpotent. Thus all orders are integral. The center has no nonzero fixed vector on $\widehat N$. A nontrivial weight stabilizer therefore has order at most three since subgroups of index three contain $Z$. In summing orders over $a$, each restriction to such a stabilizer occurs with multiplicity divisible by three. Only $\lambda=1$ remains. The congruence applied to (10.2) proves divisibility by three for the divisor of
\[
\prod_{a\in V^*} L_F^S(s,\pi\otimes\chi\otimes a)
         =L_{D_1}^S(s,\pi_{D_1}\otimes\chi_{D_1}).
\]
Omitted standard factors are regular and nonzero on $\Re s\ge1/2$. Complete there and reflect, proving Theorem D. The whole function has an entire cube root by continuation of a local root. We have proved divisibility for the aggregate. For instance, a simple zero of one twist shared by two others could contribute order three. We next use a local construction to detect multiplicity in a single twist.

One may also replace $\chi$ by a unitary binary cusp $\tau$. Use Theorem A for $\tau_E$ and the Rankin products on all fields of (10.2). All powered coefficients acquire the same extra trace. Thus the divisor of $L_{D_1}^S(s,\pi_{D_1}\times\tau_{D_1})$ is divisible by three. We retain the omissions since two standard exponents separately below $1/2$ do not place all omitted Rankin poles to the left of the critical line.

\subsection{A local representation on the original field}\label{subsec:10.2}

Twist $\Pi$ by a character from $V^*$ to make $d$ zero on the two axes. If the two diagonal values are both nonzero they are equal or opposite. Subtract their first value times the first or second coordinate respectively. Exactly one line remains exceptional. Orient it by $w\ne0$ so that
\[
f(tw)=\omega^t,\quad f(v)=1\ (v\notin\langle w\rangle),\qquad
 c_a=\mathbf1_{a=0}+\tfrac13(\mathbf1_{a(w)=1}-\mathbf1_{a(w)=0}).
\]
The known comparisons on proper subgroups remain character comparisons, with the corresponding twists.

For an element $g$ of a local parameter group let $\bar g$ denote its image in $V$. At each place $v$ of $F$ construct a local parameter $Y_v$ with trace $f(\bar g)\operatorname{tr}\phi_v(\pi)(g)$, using the projection of the Weil coordinate to $V$. If the decomposition group maps to a proper subgroup of $T$ this is a character twist. Otherwise its intersection with $N$ is invariant, hence zero or $N$. The full group cannot be a local decomposition group. Modulo wild inertia a local group is cyclic by cyclic. At residue characteristic two the quotient would still surject onto $T$, which is not cyclic by cyclic since its exponent is three. At odd residue characteristic there is no nontrivial normal wild group, since a normal $3$-group would centralize $N$ and its centralizer is $N$. Archimedean groups are cyclic. Thus full projection means a complement, conjugate to $T$. Use $\Pi$ at the corresponding degree-one place of $E$. The comparison over each cyclic subgroup gives the asserted trace on every element, and shows in all cases that restriction to all point-field completions agrees with $\Pi$. Determinants equal the original one by the cubic scalars on cyclic preimages. We have a generic admissible restricted tensor product $Y$, unramified almost everywhere with convergence far to the right.

For $\lambda\ne1$ put $\theta_\lambda=\widetilde\lambda\,f|_{T_\lambda}$ on $N\rtimes T_\lambda$. This is a character of order dividing six, nontrivial quadratic on $N$. There are four orbits of size nine and one of size twenty-seven. Indeed each of the $24$ noncentral elements fixes three nonzero weights, by the three distinct eigenvalues over $\mathbb F_4$ in \S2.2. Each stabilized weight is counted twice since its stabilizer has order three. Thus $36$ are stabilized and $27$ are free.

Put $A_a=\Lambda_F(s,\pi\otimes\chi\otimes a)$ and $Y_\chi=\Lambda_F(s,Y\otimes\chi)$. Use the convention with conductors in epsilon factors. At \textbf{all} places,
\begin{equation}
\label{eq:10-3}
Y_\chi\prod_{[\lambda]\ne[1]}\Lambda_{F_\lambda}
       (s,\pi_{F_\lambda}\otimes\chi_{F_\lambda}\otimes\theta_\lambda)
           =\Lambda_E(s,\Pi\otimes\chi_E),
\end{equation}
\begin{equation}
\label{eq:10-4}
Y_\chi^3=A_0^3\frac{\prod_{a(w)=1}A_a}{\prod_{a(w)=0}A_a}.
\end{equation}
Indeed tensor $Y$ with the permutation parameter on $G/T$. By restriction to $E$ this gives the right side of (10.3), while (3.4) and the character property on each $T_\lambda$ give the left. The same comparison works for duals and global epsilon products by \S2.4, supplying continuation with the actual epsilon factors. For (10.4) multiply the character identity by three and use the integral virtual identity of semisimple local parameters, including the auxiliary factor.

Let $K_0=D_1^{\langle w\rangle}$, cyclic cubic over $F$. The products over $a(w)=j$ are the completed standard functions over $K_0$ twisted by $(\chi a_j)_{K_0}$ for any $a_j(w)=j$. Taking orders in (10.4) and cycling the fibres by a cubic twist gives three congruent orders modulo three, at every point for every $\chi$.

\subsection{A common zero with prescribed ramification}\label{subsec:10.3}

Fix continuous unit characters at any finite set $S_0$ of finite places of $F$. Extend them to a unitary Hecke character $\chi_0$, since the product of those unit groups with other components one injects as a compact subgroup of the id\`ele classes. If $Y_\chi$ had no pole for any such $\chi$, apply \cite[Theorem 1]{CPS} to $Y\otimes\chi_0$ with tests unramified at $S_0$. The dual equation of (10.3), finite order of entire quotients and the vertical bound in \S2.4 give every required analytic property. We would obtain an automorphic representation agreeing with $Y$ outside $S_0$ after untwisting.

This is impossible. Pair $Y$ with $\pi^\vee\otimes a^{-1}$ away from finitely many places. The cube of the product equals
\[
\prod_b L^S(s,\pi\times(\pi^\vee\otimes b a^{-1}))^{3c_b}.
\]
For $a(w)=1$ there is a simple pole, since the other twists have no self-twist by cuspidality over $L$. An automorphic realization would give a meromorphic product by its cuspidal support and Rankin theory. Its cube cannot have a simple pole.

Thus some such $\chi$ forces a pole of order $b\ge1$ at $\beta$. Equation (10.3) puts it in the open strip by standard nonvanishing and reflection, and forces a zero of at least one of the five auxiliary functions there. With $m_a=\operatorname{ord}_\beta A_a$ and $r_j=\sum_{a(w)=j}m_a$, (10.4) gives
\[
r_0-r_1=3(m_0+b).
\]
In particular $r_0\ge3$. The two nonidentity terms of $r_0$ together contribute at least $2m_0+3$. One base twist therefore has at least a double zero at that same point.

There is also a linear cost, possibly for a different $\chi$ with the same unit restrictions. Take $a_0=0$, $a_1(w)=1$, and $B_j=\Lambda_{K_0}(s,\pi_{K_0}\otimes(\chi a_j)_{K_0})$. Then for all sufficiently large $T$,
\begin{equation}
\label{eq:10-5}
\sum_{j=0,1}\sum_{\substack{1/2\le\Re\beta<1\\|\Im\beta|\le T}}
        \left\lfloor\operatorname{ord}_\beta B_j/3\right\rfloor\gg T .
\end{equation}
Indeed start at $\chi_0$. The two cusps differ since otherwise change to $D_1$ would split. Choose a differing good place away from any fixed omissions by strong multiplicity one. Its place below splits in $K_0$ since otherwise the cubic character becomes trivial there. At a split place the three corresponding local lists for each cusp are identical, and the two cusps have the same determinant. Their first traces differ, since in a unitary ternary list of determinant $d$ the second elementary coefficient is $d$ times the complex conjugate of the trace. As for (8.4), use independent quadratic signs above the same rational prime, trivial at $S_0$, choosing the least discrepant residue degree. This makes one finite logarithmic derivative coefficient of $B_0/B_1$ nonzero. Apply (8.2) and reflection. The absolute order of this quotient is bounded by three times the sum of the two floors by the congruence, giving (10.5). Neither this argument nor Theorem D establishes the existence of an indivisible zero.

\section{The cyclic stabilizers of orders four and nine}\label{sec:11}

The obstruction in \S10 uses a noncharacter whose restriction to every cyclic subgroup is a character. On a cyclic group that condition already implies linearity. Nevertheless a different multiple-zero test survives.

\setcounter{theorem}{0}
\begin{theorem}\label{thm:11.1}
Let $G=N\rtimes H$ be $\mathbb F_3^2\rtimes C_4$ or $\mathbb F_2^6\rtimes C_9$ with faithful irreducible action. Put $\ell=2,3$ respectively, $J=H^\ell$, $E=L^H$, $M=L^J$, $Q=L^N$ and $K=L^{N\rtimes J}$. Write $\eta$ for a generator of the character group of $K/F$, $\epsilon=\eta_E$. Let $\pi$ have rank two or three with $\pi_L$ cuspidal. Fix any cyclic descent $\Pi$ to $E$ of the strong change to $M$. If strong change to $E$ fails, there are a unitary Hecke character $\chi$ of $F$ and a point $\beta$ in the open strip such that for some $0\le j<\ell$,
\begin{equation}
\label{eq:11-1}
\operatorname{ord}_\beta\Lambda_E(\Pi\otimes\chi_E\epsilon^j)
    >\sum_{[\lambda]\ne[1]}\operatorname{ord}_\beta
          \Lambda_Q(\pi_Q\otimes\chi_Q\lambda)\ge1.
\end{equation}
Here $\lambda$ runs over one representative of each nonzero orbit in $\widehat N$, two or seven choices respectively. Thus the left function has a multiple zero shared with at least one function on the right.
\end{theorem}

The change to $M$ exists. Over $K$ the group $J$ acts by inversion on lines in the first case and by rotations on binary planes in the second. A flag of these summands reduces the change to cubics or alternating quartics. Invariance gives the descent, and cuspidality is ensured by the top. We may normalize $\Pi$ by an $\epsilon$ twist since (11.1) allows every $j$. In rank three with $C_4$ fix the correct determinant.

\subsection{Local assembly}\label{subsec:11.1}

We seek parameters $Y_v$ over $F$ agreeing with $\pi$ over $K$ and $\Pi$ over $E$. These prescriptions agree over $M=EK$. If the decomposition group projects properly to $H$ it projects into $J$, and we use $\pi_v$. Otherwise its intersection with $N$ is invariant. When trivial, the group is a complement by coprimality. Use $\Pi$ at the unique fixed point. The other point stabilizers inside this complement are trivial since the eigenvalues of a generator on $N$ are primitive $|H|$th roots. Thus agreement on the kernel suffices for every other completion.

At full decomposition let $W$ be the local parameter group, $W_A$ the preimage of a subgroup $A$ of $G$ and $W_0$ the kernel. Let $R=\phi_v(\pi)$ and $S$ be the parameter of $\Pi$ on $W_H$, identifying them over $W_J$. The $W_0$-isotypic spaces agree. The translations fix each type because a nontrivial permutation image would be faithful by irreducibility of $N$, impossible on at most three letters. On an orbit of types of size greater than one use $R$. It agrees with $S$ in character on $W_H$ since outside $W_J$ a generator permutes the types without fixed points.

On a stable type $\sigma$ of multiplicity $m$ the intertwiners over $W_N$ give an obstruction in $H^2(N,\mathbb C^\times)$. Explicitly choose a lift for each translation and compare the product of intertwiners to the intertwiner for the sum corrected by $\sigma$ of the section defect. The scalar cocycle is determined by its alternating commutator, since commuting lifts can be rescaled to have the prescribed orders. The form is $H$-invariant by stability. If nonzero it is perfect, requiring $m^2\ge |N|$ from the distinct conjugation characters of the inverse projective action on the multiplicity space. This leaves only rank three with $C_4$, $m=3$ and $\sigma$ a line.

With trivial obstruction the extensions to $W_N$ are a torsor for $\widehat N$. A generator acts affinely with linear part fixed-point-free off zero, hence has exactly one fixed extension. Every other orbit has length $|H|>m$. Factoring out any extension leaves an ordinary representation of $N$, so the multiset occurring in $R$ consists of $m$ copies of the fixed extension. Consequently $S(h)R(h)^{-1}$ commutes with $R(W_N)$ for $h\in W_H$ since it acts on the multiplicity space. Use $R$ on $W_N$ and $S$ on $W_H$. The conjugation relation and agreement on $W_0$ give the desired parameter on $W$, equal to $R$ on $W_{N\rtimes J}$.

At the exceptional places left above use $Y_v=R$. All parameters are admissible and Frobenius semisimple by restriction to a finite-index subgroup. The unchanged real shifts of tempered blocks give genericity as in \S2.3. They are unramified almost everywhere. If the determinant discrepancy over $E$ is $\epsilon^a$, then $\det Y=(\det\pi)\eta^a$. Indeed the correction is trivial over $K$ and any other element projects to a generator and fixes one point. In the exceptional case $a=0$ by normalization.

\subsection{The exceptional local constants}\label{subsec:11.2}

Here $G=\mathbb F_3^2\rtimes C_4$ and the derived group is $N$. Modulo wild inertia a finite local group has cyclic derived group. The wild image must therefore meet $N$ nontrivially, hence contain it by irreducibility. The residue characteristic is three and the image equals $N$. Lift a basis to two wild elements. Their commutator $c$ lies in $W_0$ and in the wild inertia over the unique point-field place. The nontrivial obstruction means $R(c)$ is a nonidentity scalar. Every character pulled back from the base kills $c$.

Over $W_H$ both lists split into lines, since $W_0$ acts by a common scalar and the quotient is cyclic. Divide both triples by a fixed line $\kappa$ of the first. The remaining characters factor through $C_4$ and have equal products by determinants. They are at most tame. For every base twist $\chi$, $\mu=\kappa\chi_E$ has conductor $a\ge2$ by its value on $c$.

For clarity, if $\xi$ is trivial on principal units, the ratio of epsilon factors for $\mu\xi$ and $\mu$ is multiplicative in $\xi$, also at $a=2$. In Tate's finite sum \cite[equation 2.4]{Bi} choose $d$ so that $\psi(u/d)$ has conductor $a$ on the integers. Group the unit terms $\mu(u)^{-1}\psi(u/d)$ by multiplication by $1+x$ for $x\in\mathfrak p^{a-1}/\mathfrak p^a$. This group is additive since $2(a-1)\ge a$. Orthogonality kills the sum unless $\psi(ux/d)=\mu(1+x)$ on the last layer. The perfect residue pairing gives one residue class of $u$, unchanged by $\xi$. The multiplier is therefore $\xi(d)/\xi(u)$ on that class. The conductor and powers involving $s$ are unchanged. Hence the epsilon products of the two triples coincide after every base twist. Their standard local factors are one by ramification. The same applies to the duals.

\subsection{The global quotient and residual local equality}\label{subsec:11.3}

Put
\[
\begin{aligned}
 A_j&=\Lambda_F(\pi\otimes\chi\eta^j),&
 P_j&=\Lambda_E(\Pi\otimes\chi_E\epsilon^j),\\
 Y_j&=\Lambda_F(Y\otimes\chi\eta^j),&
 B_\chi&=\prod_{[\lambda]\ne[1]}\Lambda_Q(\pi_Q\otimes\chi_Q\lambda).
 \end{aligned}
\]
The orbit identity (3.4) has trivial stabilizers on the nonzero weights and $\eta$ restricts trivially on $N$. Restriction over $K$ and the point-field permutation representation give respectively
\begin{equation}
\label{eq:11-2}
\prod_j Y_j=\prod_j A_j,\qquad P_j=Y_j B_\chi .
\end{equation}
These are full local identities, with \S11.2 providing the substitution at the exceptional places, including the $\eta$ twists. As for (10.3), the dual and global epsilon identities hold by the product of induction constants. The quotient gives meromorphic continuation and the actual functional equations.

If $Y_0$ is entire for every unitary $\chi$, \S2.4 applies by the same order and vertical bounds as in \S10.3. Then $Y$ is a cusp whose cyclic change to $K$ is that of $\pi$, so $Y=\pi\otimes\eta^i$. Away from the exceptional case restriction and removal of $\epsilon^i$ gives strong change. In the exceptional case the determinant forces $Y=\pi$ and we have equality on $E$ away from the exceptional places.

It remains to recover those parameters. On $\operatorname{End}R$ the nine translation matrix lines give character one for every nonidentity element of $H$ and nine at the identity. Fourier inversion gives character multiplicities $(3,2,2,2)$ on $H$. Thus the first triple after division by $\kappa$ has three distinct characters, since the sum of squared multiplicities is three. The second has the same parity totals on restriction to $J$. If distinct its missing character is fixed by the determinant. Otherwise it has one doubled character and a singleton of opposite parity, with endomorphism multiplicities $(5,2,0,2)$. Each disagreement therefore contributes $2(1-\epsilon_w)$ to the endomorphism difference.

Compare the completed endomorphism function of $\Pi$ with the formal restriction to $E$ of that of $\pi$. The latter is the product of the endomorphism function over $F$ and the pair functions of $\pi_Q$ against $\pi_Q^\vee\otimes\lambda$ over the nonzero orbits by (3.4). Both products have self-dual functional equations since inversion permutes the orbits. With conductor powers in epsilon factors their quotient is
\[
\prod_{w\text{ differing}}
                  \left(\zeta_w(s)/L_w(s,\epsilon_w)\right)^2 .
\]
It is a unit at one. At zero every factor has a double pole, whether the nontrivial quadratic is ramified or unramified. Reflection forces the product to be a unit there as well. There can be no disagreement.

Failure of strong change thus gives an actual pole of some $Y_0$, inside the strip by (11.2) and cuspidal nonvanishing on the boundary. At that point put $b=\operatorname{ord} B_\chi\ge1$. We have $\operatorname{ord}P_0<b$ and $\sum_j\operatorname{ord}P_j=\ell b+\sum_j\operatorname{ord} A_j\ge\ell b$. Some numerator has order strictly greater than $b$, proving (11.1). $\square$

The product identity (11.2) allows an aggregate simple zero on the base. For example $b=1$, one simple $A$ zero, numerator orders $0,3$ and any remaining order one satisfy it. The existence of the simultaneous zeros in (11.1) remains open. The results above give criteria for transfer in the exceptional steps and do not settle arbitrary solvable base change or general Artin holomorphy.

\section{Discussion}\label{sec:discussion}

The results of this paper delineate both the reach and the sharp analytic boundary of non-regular solvable base change in ranks two and three. On the positive side, comparing descents across Sylow subgroups and detecting hidden determinants through Rankin--Selberg poles establishes simultaneous strong base change across arbitrary nested intermediate fields in classes $\mathcal{B}$, $\mathcal{C}$, and $\mathcal{O}$ without archimedean regularity or weight constraints (Theorem~A). This lifts totally real icosahedral modularity directly into intermediate fields with complex places across all four nontrivial ordinary irreducibles of $A_5$ (Theorem~B), yields unconditional solvable Artin holomorphy in degrees dividing $6$ and $12$ under a purely local two-generator $3$-subgroup condition (Theorem~C), and delivers explicit unconditional nonsplit-prime agreement densities reaching $1$ for every odd $q$-group with $q \ge 7$ (Figure~\ref{fig:densities}).

On the boundary side, the noncyclic affine degree-$64$ group $\mathbb{F}_2^6 \rtimes T$ (Theorem~D, Figure~\ref{fig:classes-obstruction}) and the cyclic degree-$9$ and degree-$64$ actions $\mathbb{F}_3^2 \rtimes C_4$ and $\mathbb{F}_2^6 \rtimes C_9$ (Theorem~\ref{thm:11.1}) isolate the exact remaining obstructions: any failure of strong transfer forces rigid zero-multiplicity phenomena---divisibility by three of every zero order over $D_1$ together with a linear-in-$T$ supply of triple zeros over the cubic subfield $K_0$, or shared multiple zeros across twisted completed $L$-functions. Ruling out these multiple-zero configurations, or obtaining unconditional ternary adjoint lifts beyond the discrete-series regime of \cite[Theorems~1.2 and 1.3]{Ga}, remains an inviting direction for future work.

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, steered by the author, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author stands behind every result and claim in this paper and assumes full responsibility for its correctness.

\end{document}